\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\FK}{\varphi}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dia}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Int}{\operatorname{int}}

\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\calL}{\mathcal L}
\newcommand{\calS}{\mathcal S}
\newcommand{\calG}{\mathcal G}

\newcommand{\tE}{\widetilde{\mathbb E}}
\newcommand{\tP}{\widetilde{\mathbb P}}
\newcommand{\DOZZ}{\mathrm{ImDOZZ}}
\title{Coulomb-gas identities for conformal loop ensembles\\and lattice three-point nesting}
\author{Yan Ru Pei\\\texttt{yanrpei@gmail.com}}
\date{Version 3, December 24, 2026\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25593843}{doi:10.5281/zenodo.25593843}}
\hypersetup{pdftitle={Coulomb-gas identities for conformal loop ensembles and lattice three-point nesting},pdfauthor={Yan Ru Pei}}
\begin{document}
\maketitle
\begin{abstract}
We prove a Coulomb-gas identity for nested whole-plane conformal loop ensembles
with parameter $4<\kappa\le6$. For every finite neutral combination of circle
measures, with arbitrary real charges and possibly overlapping circles, the
expectation of the cosine loop product converges, as a diameter cutoff is
removed, to the Gaussian characteristic functional with variance multiplier
$\kappa/(2\pi)$. The resulting circle-regularized electric correlations have
an explicit pairwise power law and amplitude one. We also identify the
three-point nesting ratio of critical square-lattice FK loops, for
$1\le q<4$, with the imaginary DOZZ structure constant and its geometric
factor, for arbitrary reference pairs and arbitrary primal or dual marked
sites. The first result uses exact centering and a mesh-uniform concentration
estimate to remove small loops from the Baxter--Kelland--Wu identity. The
second compares two local truncations of point nesting and cancels their
per-point factors before applying the continuum three-point formula.
Both results rest on theorems from recent preprints of OpenAI, which are not
yet refereed and which we take as given. For both we use the convergence of the
FK loops in the whole plane. A public audit disputes the proof of this theorem
in the earlier of two preprints, and the proof in the later one shares the
disputed step. For the first result we also use the Gaussian limit of the
six-vertex height function and an earlier preprint of the author, and for the
second estimates for loops near a marked point.
\end{abstract}
\section{Main results and their two normalizations}\label{sec:results}

Loop nesting records how interfaces separate prescribed parts of the plane.
The Coulomb-gas method predicts that suitable electric weights on these
loops have Gaussian correlations. A second prediction, due to
Ikhlef, Jacobsen and Saleur, concerns the ratio between three-point and
two-point nesting partition functions and involves the imaginary DOZZ
structure constant. We prove these statements, given theorems from recent
preprints that are listed in Section~\ref{sec:status}, for two different
regularizations: circle averages for the electric identity, and marked
lattice faces for the three-point ratio. Their small-scale behavior is
different, and the proofs keep the two normalizations separate.

\subsection{Neutral circle charges}
For $1\le q<4$, write
\begin{equation}\label{eq:parameters}
 \lambda=\arccos(\sqrt q/2),\qquad
 \kappa=\frac{4\pi}{\pi-\lambda},\qquad
 \sigma^2=\frac{\kappa}{2\pi}=\frac2{\pi-\lambda},\qquad
 c(t)=\frac{\cos(t+\lambda)}{\cos\lambda}.
\end{equation}
Thus $4<\kappa\le6$. Let $\mu_{x,r}$ be uniform probability measure on
$\partial B_r(x)$, and let
\begin{equation}\label{eq:charges}
 \phi=\sum_{i=1}^k s_i\mu_{x_i,r_i},\qquad
 r_i>0,\quad s_i\in\R,\quad \sum_i s_i=0.
\end{equation}
The last condition is neutrality. The circles may coincide, intersect,
or enclose one another. Define
\begin{equation}\label{eq:energy}
 \Sigma(\phi)=\iint -\frac1{2\pi}\log|x-y|\,\phi(\dd x)\phi(\dd y).
\end{equation}
The logarithmic singularity is integrable against these circle measures,
including coincident circles. Neutrality makes the energy independent of
the additive constant in the logarithmic kernel.

For a bounded, unoriented loop $\ell$, throughout the paper
\begin{equation}\label{eq:interior}
 \Int\ell=\{z\in\C\setminus\ell:\ind(\ell,z)\ne0\}.
\end{equation}
The sign of the index depends on orientation, but its nonvanishing does
not. This convention matters for the nonsimple loops at $\kappa>4$:
the union of all bounded complementary components need not be the
index interior.

\begin{theorem}[Coulomb-gas identity, given the theorems of {\cite{openai-2026-223a}}, {\cite{openai-2026-225}} and {\cite{pei-uniqueness}}]\label{thm:circle}
Let $1\le q<4$, with the parameters in \eqref{eq:parameters}, and let
$\Gamma$ be nested whole-plane $\CLE_\kappa$. For every $\phi$ in
\eqref{eq:charges} and every $\eta>0$, the product
\[
 \Pi_\eta(\Gamma)=
 \prod_{\substack{\ell\in\Gamma\\\dia\ell\ge\eta}}
 c\bigl(\phi(\Int\ell)\bigr)
\]
has almost surely only finitely many factors different from one and is
integrable. Moreover,
\begin{equation}\label{eq:circle-main}
 \lim_{\eta\downarrow0}\E\Pi_\eta(\Gamma)
   =\exp\bigl(-\tfrac12\sigma^2\Sigma(\phi)\bigr).
\end{equation}
\end{theorem}

The expectation in \eqref{eq:circle-main} is defined by diameter cutoff.
In particular, no positivity restriction is imposed on the factors for
macroscopic loops. The theorem concerns the cutoff expectations; it does
not require an almost sure limit of the products.

\begin{corollary}[Circle-regularized electric correlations, under the same inputs]\label{cor:electric}
Let $x_1,\ldots,x_k$ be distinct, let $t_i\in\R$ satisfy $\sum_i t_i=0$,
and suppose $0<\eps\le\frac12\min_{i\ne j}|x_i-x_j|$. Set
$a=\sigma^2/(4\pi)=\kappa/(8\pi^2)$. Then
\begin{equation}\label{eq:electric}
 \lim_{\eta\downarrow0}\E
 \prod_{\substack{\ell\in\Gamma\\\dia\ell\ge\eta}}
 c\left(\sum_i t_i\mu_{x_i,\eps}(\Int\ell)\right)
 =\eps^{a\sum_i t_i^2}
   \prod_{i<j}|x_i-x_j|^{2at_it_j}.
\end{equation}
\end{corollary}

The Coulomb-gas prediction and its orientation-weight construction are
classical; see Cardy \cite[Section~2.4]{cardy-2005}. At $\kappa=4$, the
corresponding Gaussian identity is supplied by the Miller--Sheffield
coupling of signed $\CLE_4$ nesting with the Gaussian free field, as
described in \cite{mww-2015}. Ang, Cai, Sun and Wu
\cite[Section~1.6]{acs-2021} explain the difficulty of assigning a
continuum meaning to the complex loop weights when $\kappa\ne4$.
Theorem~\ref{thm:circle} gives such a meaning for the neutral circle
functionals above. It does not construct a field of independently
probability-distributed loop labels: for $\lambda>0$, the real function
$c$ is not even and hence is not a characteristic function of a real
random variable. In particular this is a different question from
\cite[Question~3]{mww-2015}.

For two opposite charges, the exponent structure of
\eqref{eq:electric} also occurs in the three-point nesting formula of
\cite[Theorem~1.5]{acs-2021}, with the third point sent to infinity and
ball rather than circle regularization, in the positive-weight charge
range. The circle average here fixes the amplitude to one and permits
all real charges. Lattice electric correlations at collinear point
insertions are treated in \cite[Proposition~5.1]{openai-2026-223b}; their
local normalization differs from \eqref{eq:electric}.

\subsection{The lattice three-point ratio}
Let $\FK_\delta$ be the critical FK law on $\delta\Z^2$ with cluster
weight $q$, so $p=\sqrt q/(1+\sqrt q)$. For $1\le q\le4$ this
whole-plane law is unique, and there are no infinite primal or dual
clusters \cite{beffara-duminil-copin-2012,dst-2017}.
Marked sites below may be primal vertices or dual vertices, equivalently
centres of faces of the medial lattice. Medial loops can be separated
at their bounces without crossing a marked site. A loop separates one
marked site from two others if its winding at that site differs from
its winding at both others.

\begin{theorem}[Lattice three-point nesting, given the theorem of {\cite{openai-2026-223f}} and the estimates of {\cite[Section~3]{openai-2026-223b}}]\label{thm:ijs}
Let $1\le q<4$ and $n_1,n_2,n_3\in(0,2]$. Let $z_1,z_2,z_3\in\C$
be distinct, and let $\omega_1\ne\omega_2$. Choose arbitrary primal
or dual sites $z_i^\delta\to z_i$ and $w_a^\delta\to\omega_a$.
Let $X_i$ count the loops separating $z_i^\delta$ from the other two
marked sites, and let $N(w_1^\delta,w_2^\delta)$ count the loops
separating the reference pair. Put
\[
 G_3=\FK_\delta\left[\prod_{i=1}^3(n_i/\sqrt q)^{X_i}\right],
 \qquad
 G_2(n_i)=\FK_\delta\left[(n_i/\sqrt q)^{N(w_1^\delta,w_2^\delta)}\right].
\]
With $b=2/\sqrt\kappa$ and
\begin{gather*}
 P_0=\tfrac12(b^{-1}-b),\qquad
 n_i=2\cos(2\pi bP_i),\qquad -\pi/2<2\pi bP_i<\pi/2,\\
 \widehat\alpha_i=P_0-P_i,\qquad
 \Delta_i=2(P_i^2-P_0^2),\qquad
 \Delta_{ij}=\tfrac12(\Delta_i+\Delta_j-\Delta_k)
 \quad(\{i,j,k\}=\{1,2,3\}),
\end{gather*}
one has, as $\delta\downarrow0$ through arbitrary positive reals,
\begin{equation}\label{eq:ijs}
 \frac{G_3}{\sqrt{G_2(n_1)G_2(n_2)G_2(n_3)}}
 \longrightarrow
 C_b^{\DOZZ}(\widehat\alpha_1,\widehat\alpha_2,\widehat\alpha_3)
 \prod_{i<j}|z_i-z_j|^{-2\Delta_{ij}}
 |\omega_1-\omega_2|^{\Delta_1+\Delta_2+\Delta_3}.
\end{equation}
Here $C_b^{\DOZZ}$ has the normalization of
\cite[(1.9)--(1.12)]{acs-2021}. The limit is independent of every
choice of primal or dual parity along the approximating sequences.
\end{theorem}

Ikhlef, Jacobsen and Saleur \cite{ijs-2016} proposed the three-point
constant for loop models. The continuum nesting formula was proved by
Ang, Cai, Sun and Wu \cite[Theorem~1.5]{acs-2021}. For the square lattice,
\cite[Proposition~3.2]{openai-2026-223b} gives normalized multipoint
nesting limits through a maximum-radius truncation. The passage to
the minimum-distance truncation used in the continuum formula requires
a further comparison. We prove that comparison for arbitrary positive
weights. Each marked point contributes a factor depending only on its
weight, the cutoff and the mesh. Those factors cancel exactly in
\eqref{eq:ijs}, including when the reference pair is unrelated to the
three insertion points. The locality argument carries a possibly
unbounded local observable through the regeneration coupling of
\cite[Section~3]{openai-2026-223b}.

\subsection{Proof mechanisms and inputs}
For circle charges, the finite Baxter--Kelland--Wu identity and the
six-vertex height limit give
\begin{equation}\label{eq:lattice-electric-intro}
 \lim_{\delta\downarrow0}\FK_\delta
 \prod_{\ell\in\calL_\delta}c\bigl(\phi(\Int\ell)\bigr)
 =e^{-\sigma^2\Sigma(\phi)/2}.
\end{equation}
Appendix~\ref{app:electric} derives this from Lis's finite algebra
\cite{lis-2021}, zero-slope uniqueness \cite{pei-uniqueness}, and the
height theorem \cite[Theorem~1.1(1)]{openai-2026-225}. The last two are
from preprints that have not been refereed.
The lattice rotation and its mesh-dependent half-step translation are
included there. Formula \eqref{eq:lattice-electric-intro} is the
circle-measure case of the characteristic-functional formula stated in
\cite[Corollary~3.2]{dkl-2026}.

The loop limit \cite[Theorem~1.1(ii)]{openai-2026-223a}, which we take as
given from a preprint that has not been refereed, transfers products
with a fixed positive diameter cutoff. It does not by itself control
the discarded loops. Our main estimate, Proposition~\ref{prop:small},
does: for neutral circle charges their product tends to one in every
finite $L^p$, uniformly in the mesh. Exact centering removes the linear
term of $\log c$, and concentration along each circle controls the
remaining fluctuations. Section~\ref{sec:continuum} then takes the
mesh limit first and the diameter cutoff limit second.

For point insertions, small loops instead produce a nontrivial local
normalization. Sections~\ref{sec:point} and \ref{sec:ratio} compare
the two truncations, remove that normalization in the ratio, and use
the continuum three-point theorem. Appendices~\ref{app:crossing} and
\ref{app:matching} provide the uniform crossing moments and the
measurable matching space used in both passages.
The circle result treats the neutral sector with fixed positive radii;
it asserts neither a background-charge identity nor general M\"obius
covariance. Both continuum conclusions here have $q<4$; the
small-loop estimate itself also holds at $q=4$.

\subsection{What the results rest on}\label{sec:status}

We take as given theorems from four preprints of OpenAI and one of the author.
None of them has been refereed. Theorem~\ref{thm:circle} and
Corollary~\ref{cor:electric} also depend on the preprint~\cite{dkl-2026}, through
two of these.

\paragraph{The loop limit.} Theorem~\ref{thm:circle},
Corollary~\ref{cor:electric} and Theorem~\ref{thm:ijs} rest on the convergence
of the FK loops in the whole plane to a nested whole-plane $\CLE_\kappa$. We use
it in Lemmas~\ref{lem:fixed-diameter} and~\ref{lem:fixed-ball}, and quote it
from \cite[Theorem~1.1(ii)]{openai-2026-223a} and from
\cite[Theorem~1.1(ii)]{openai-2026-223f}. The second preprint is the later one,
and its theorem is stated for $1\le q\le4$.
For \(1\le q<4\) this theorem is the same statement as Theorem~1.1(ii) of the earlier
preprint~\cite{openai-2026-223a}. The proof in~\cite{openai-2026-223f} for \(q<4\)
follows~\cite{openai-2026-223a}, and its Section~9.3 contains the same estimate (9.7).
So the objection which we describe now concerns it as well, and it is no
independent support. The audit described below also covers~\cite{openai-2026-223f}. It
reports no gap there, but notes that it could not check the argument of
Section~9 line by line. That the objection applies to~\cite{openai-2026-223f} is our own
conclusion.

A public audit~\cite{jardine-2026}, carried out with AI agents, concludes that
the main theorem of~\cite{openai-2026-223a} is not established by the proof as written.
It rates this finding critical, and reports that three further AI checks
tried to refute it and did not. The objection concerns the power saving in
(9.7) of~\cite{openai-2026-223a} (Section~9.3 there, Section~7.3 in the numbering of the
audit), which is used to estimate mixed second differences of a certain
function. According to the audit, its derivation never uses the
differences. The same argument would then also bound the function itself,
which contradicts other statements of~\cite{openai-2026-223a}, so that some step would
have to be false. AI readers examined this objection for us. The first two
agreed with the audit. The later ones did not, and neither do we. After taking differences only finitely many terms
remain, and each costs only a constant. For the function itself the number
of terms is of the order of the inverse mesh size, and in a part of the
argument the text gives no bound for their sum. So the argument, as
written, does not give a power saving for the function itself. The estimate~(9.7) is
derived in our note~\cite[Sections~3--5]{pei-saving-2026} from other statements
of~\cite{openai-2026-223a}, which the note does not prove, and Section~6 of the note answers
the objection. The points in the proof of Theorem~1.1(ii) of~\cite{openai-2026-223a} for
which we found that a repair is needed are listed in Section~8 of the note. The
list need not be complete. See
also~\cite[Section~1.1]{pei-jordan-2026}. The estimate is disputed, and
both theorems and the corollary depend on it. Our check does not replace peer
review.

\paragraph{The height function.} Theorem~\ref{thm:circle} and
Corollary~\ref{cor:electric} also rest on the lattice
limit~\eqref{eq:lattice-electric-intro}, that is,
Proposition~\ref{prop:lattice-electric}. It uses the Gaussian limit of the
six-vertex height function \cite[Theorem~1.1(1)]{openai-2026-225} and the
uniqueness theorem \cite[Theorem~1.2]{pei-uniqueness}. It does not use the loop
limit. The audit~\cite{jardine-2026} reports no gap in~\cite{openai-2026-225},
but notes that several steps are only sketched there. For our parameters the
proof in~\cite{openai-2026-225} identifies the plane law through a
characterization that is not proved there. A proof is
in~\cite[Corollary~1.3]{pei-uniqueness}. That paper is a preprint of the author,
and it uses results of the preprint~\cite{dkl-2026}. The proof
in~\cite{openai-2026-225} uses results of~\cite{dkl-2026} too, so our two
statements depend on that preprint as well. The limit is also stated
in~\cite[Corollary~3.2]{dkl-2026}.

AI tools checked the proof of~\cite[Theorem~1.1(1)]{openai-2026-225} for our
parameters, and the parts of~\cite{dkl-2026} which it uses. Several steps need a
repair or another argument. They are listed
in~\cite[Appendix~C]{pei-nesting-2026}, a preprint of the author which has not
been refereed. In our view none of them affects the statement that we use. This
check does not replace peer review either.

\paragraph{Estimates near a marked point.} Theorem~\ref{thm:ijs} also rests on
Section~3 of~\cite{openai-2026-223b}. We use the coupling of
Proposition~3.1 there, the estimates (3.4) and~(3.14), the bounds and the
comparison~(3.18) for Proposition~3.2, and the search for screens in its proof.
They enter in Lemma~\ref{lem:locality} and
Propositions~\ref{prop:normalization} and~\ref{prop:crossers}. The audit lists
\cite{openai-2026-223b} as inheriting the finding on~\cite{openai-2026-223a}.
The main results of~\cite{openai-2026-223b} use the loop limit. AI tools checked
the estimates listed here, and not the rest of that preprint. The estimates
concern the lattice model, and no use of the loop limit was found in their
proofs. Some steps had to be written out, among them the Markov property of the
coupling with respect to the joint history of the two chains (pp.~13--14 there).
The proofs of these estimates also use three lemmas of Section~2
of~\cite{openai-2026-223a}, on collars, passage counts and tilts (Lemmas~2.3, 2.5
and~2.6 there). They come before the disputed step and do not use it. The check
covered the proof of Lemma~2.6. In place of Lemma~2.3 it used the refereed
estimate~\cite[Proposition~2.9]{duminil-copin-manolescu-2022}, and in place of
Lemma~2.5 another argument, and not the proofs in~\cite{openai-2026-223a}. This
check does not replace peer review either. Theorem~\ref{thm:ijs} does not use the limit of the height function. The
continuum three-point formula~\cite{acs-2021} is refereed.

\paragraph{What needs none of these.} The small-loop estimate,
Proposition~\ref{prop:small}, and the other results of Section~\ref{sec:small},
Lemma~\ref{lem:point-moments}, and everything in Appendices~\ref{app:crossing}
and~\ref{app:matching} use only refereed results.

\paragraph{Change since version 2.}
Version~2 of December 23, 2026 said that~\cite{pei-saving-2026} writes out the
estimate~(9.7) and lists the points in the proof of~\cite{openai-2026-223a} that need
repairs. That note derives the estimate from other statements of~\cite{openai-2026-223a},
which it does not prove. Its list concerns the proof of Theorem~1.1(ii)
of~\cite{openai-2026-223a} only and need not be complete. The text above now says so. Nothing else has changed.

\paragraph{Changes since version 1.} Version~1 of November 16, 2026 cited these
preprints, but did not say that they have not been refereed, or that a public
audit disputes the proof of the loop limit in~\cite{openai-2026-223a}. The abstract, this section, the headings of the
theorems and short remarks in Section~\ref{sec:results},
Sections~\ref{sec:continuum} and~\ref{sec:point} and
Appendix~\ref{app:electric} now say so. The references
\cite{jardine-2026,pei-jordan-2026,pei-nesting-2026,pei-saving-2026} are new, some journal references were added,
a locator in Section~\ref{sec:point} was corrected, and there is a note on AI
assistance. The statements of the theorems and their
proofs are the same.

\section{Removing small loops from circle functionals}\label{sec:small}

In this section $1\le q\le4$, $\lambda=\arccos(\sqrt q/2)$, and
$\calL_\delta$ is the collection of straight medial loop drawings.
At a bounce the curve passes twice through the medial vertex; its
interior is \eqref{eq:interior}. Circle measures give zero mass to
medial edges, so their interior masses equal the masses of the enclosed
open faces. Separating bounces by a distance tending to zero gives the
same masses. All constants may depend on $q$ and the fixed charges,
but not on $\delta$.

Write $t_\ell=\phi(\Int\ell)$ and
\[
 A_\phi^{<\eta}=\prod_{\dia\ell<\eta}c(t_\ell),\qquad
 A_\phi^{\ge\eta}=\prod_{\dia\ell\ge\eta}c(t_\ell),\qquad
 A_\phi=\prod_{\ell\in\calL_\delta}c(t_\ell).
\]
At fixed mesh only finitely many factors differ from one. Indeed, a
loop with nonzero charge content must cross an edge in a fixed finite
connected set of medial faces containing the support of $\phi$.
Loops surrounding that whole set have zero charge by neutrality.

\begin{proposition}[Small-loop restriction]\label{prop:small}
For every $\phi$ in \eqref{eq:charges} and every $1\le p<\infty$,
\begin{equation}\label{eq:small-lp}
 \lim_{\eta\downarrow0}\sup_{\delta>0}
 \FK_\delta\bigl[|A_\phi^{<\eta}-1|^p\bigr]=0.
\end{equation}
There is $\eta_1=\eta_1(p,\phi,q)>0$ such that
\begin{equation}\label{eq:large-lp}
 \sup_{0<\delta\le\eta_1/16}\ \sup_{0<\eta\le\eta_1}
 \FK_\delta\bigl[|A_\phi^{\ge\eta}|^p\bigr]<\infty.
\end{equation}
Consequently, with $\eta_1=\eta_1(2,\phi,q)$,
\begin{equation}\label{eq:restriction}
 \lim_{\eta\downarrow0}\sup_{0<\delta\le\eta_1/16}
 \left|\FK_\delta[A_\phi]-\FK_\delta[A_\phi^{\ge\eta}]\right|=0.
\end{equation}
\end{proposition}

A related restriction to large loops for polynomial functionals of
point-height differences is stated in \cite[(175)]{dkl-2026}.
The estimate here concerns the cosine product, with circle charges,
in $L^p$ uniformly over the mesh. Its proof combines the following
centering identity with a concentration estimate.

\subsection{Exact centering and circle geometry}
\begin{lemma}[Exact centering]\label{lem:center}
For $z$ off the medial edges put
$N_\eta(z)=\#\{\ell:\dia\ell<\eta,\ z\in\Int\ell\}$.
Then $m_\delta(\eta)=\FK_\delta[N_\eta(z)]$ does not depend on $z$.
For every compactly supported finite signed measure $\nu$ that gives
zero mass to medial edges,
\[
 \FK_\delta\sum_{\dia\ell<\eta}\nu(\Int\ell)
   =m_\delta(\eta)\nu(\C).
\]
\end{lemma}
\begin{proof}
Every loop counted by $N_\eta(z)$ lies in $B(z,\eta)$ and meets a
generic segment of length $\eta$ from $z$. Distinct loops use distinct
medial edges, so $N_\eta(z)\le C\eta/\delta+C$ deterministically.
The count is constant on each open medial face. The critical FK law is
self-dual: the dual configuration has the same law after translation
by $(\delta/2,\delta/2)$. This follows from planar duality
\cite[Theorem~6.13]{grimmett-2006}, the self-dual critical point, and
uniqueness \cite{beffara-duminil-copin-2012,dst-2017}.
Duality preserves the unoriented loop collection. Thus its law is
invariant under the half-step translation and under $\delta\Z^2$
translations, a group acting transitively on medial faces. This loop
symmetry is also recorded in \cite[Section~2.1]{openai-2026-223b}.
The expectation is therefore constant. The deterministic bound permits
Fubini, which proves the last identity.
\end{proof}

If $\mu=\mu_{x,r}$ and $\dia\ell=d<r$, then
\begin{equation}\label{eq:arc-mass}
 \mu(\Int\ell)\le\frac d{4r}.
\end{equation}
Indeed, $\Int\ell\subset\operatorname{conv}\ell$, a set of diameter
$d$. Points of its intersection with the circle have pairwise angular
distance at most $\theta=2\arcsin(d/(2r))<\pi/3$. Such a set lies
in an arc of angular length $\theta$: relative to one point all signed
angles lie in $[-\theta,\theta]$, and opposite signed angles cannot
have difference greater than $\theta$, since the complementary angular
distance is at least $2\pi-2\theta>\theta$. Hence its mass is at most
$\theta/(2\pi)\le d/(4r)$. Also, if $z\in\Int\ell$ and
$\dia\ell<\sigma$, then $\ell\subset B(z,\sigma)$.

\subsection{Concentration on one circle}
For $\mu=\mu_{x,r}$ define
\begin{gather*}
 n_\sigma(z)=\#\{\ell:\sigma/2\le\dia\ell<\sigma, z\in\Int\ell\},
 \qquad Z_\sigma=\int n_\sigma\dd\mu,\\
 S_\eta^\mu=\sum_{\dia\ell<\eta}\mu(\Int\ell),\qquad
 \overline S_\eta^\mu=S_\eta^\mu-\FK_\delta S_\eta^\mu,\qquad
 Q_\eta^\mu=\sum_{\dia\ell<\eta}\mu(\Int\ell)^2.
\end{gather*}
We use the ratio-mixing estimate
\cite[Proposition~2.9]{duminil-copin-manolescu-2022}: for events $A$
in $\Lambda_r$ and $B$ outside $\Lambda_R$, with $R/r\ge L_0$,
\begin{equation}\label{eq:mix}
 |\FK(A\cap B)-\FK(A)\FK(B)|
 \le(r/R)^{c_{\rm mix}}\FK(A)\FK(B).
\end{equation}
We take $0<c_{\rm mix}\le1$. The estimate is uniform in boundary
conditions. Its whole-plane form follows by finite-volume limits;
monotone classes extend it to the exterior sigma field, and layer-cake
integration extends it to nonnegative functions. The crossing-tail
estimate in Appendix~\ref{app:crossing} supplies all exponential moments
of the number of loops of diameter comparable to $\sigma$ meeting a
ball of radius comparable to $\sigma$.

\begin{lemma}[One-scale concentration]\label{lem:one-scale}
There are $C_1,K_S<\infty$, depending only on $q$, such that, for
$0<\sigma\le r/K_S$, every $\delta>0$, and
$|w|\le(\pi/2)(r/\sigma)^{1/2}$,
\begin{equation}\label{eq:one-scale}
 \log\FK_\delta e^{w(Z_\sigma-\FK_\delta Z_\sigma)}
 \le C_1\left(w^2(\sigma/r)^{1/2}
                 +|w|(\sigma/r)^{c_{\rm mix}/2}\right).
\end{equation}
\end{lemma}
\begin{proof}
For $\sigma\le\delta$ the sum is empty. Otherwise partition the circle
into $J=\lceil2\pi r/\sigma\rceil$ equal consecutive arcs $D_j$,
of lengths in $[\sigma/2,\sigma]$, with midpoints $y_j$. Put
$\tau_j=\int_{D_j}n_\sigma\dd\mu$ and
$\overline\tau_j=\tau_j-\FK_\delta\tau_j$. A loop counted here is
contained in $B(y_j,3\sigma/2)$. Its pairings, and hence $\tau_j$, are
determined in $\Lambda_{4\sigma}(y'_j)$, where $y'_j$ is a nearest
lattice site. Moreover
\[
 0\le\tau_j\le\frac\sigma{2\pi r}n_j^*,\qquad
 \sup\FK_\delta e^{a n_j^*}<\infty\quad(a\ge0),
\]
where $n_j^*$ counts loops of diameter at least $\sigma/2$ meeting
$B(y_j,3\sigma/2)$. The moment bound follows from
Corollary~\ref{cor:local-count}; at fewer than $48$ lattice units the
count is bounded by the number of medial edges in a fixed ball.

Let $m=K+1=\lceil(r/\sigma)^{1/2}\rceil$ and choose $K_S$ large
enough that $K\ge\max(96L_0,32)$. Put $J'=m\lfloor J/m\rfloor$.
Partition $\{1,\ldots,J'\}$ into its residue classes modulo $m$ and
make the remaining indices singletons. There are at most $2m$ classes,
each with at most $8\pi r/(m\sigma)$ members. Distinct members of a
class have cyclic gap at least $m$, so their midpoints have distance
at least $m\sigma/\pi\ge K\sigma/4$. All regions associated with
the other members of a class lie outside
$\Lambda_{K\sigma/24}(y'_j)$. Thus \eqref{eq:mix} applies with
$\eps_K\le(96/K)^{c_{\rm mix}}$.

For nonnegative $F,G$ supported in these two separated regions,
splitting $F-\FK F$ into positive and negative parts in
\eqref{eq:mix} gives the more useful centered form
\begin{equation}\label{eq:centered-mix}
 \FK[FG]\le\FK[F]\FK[G]
   +\eps_K\FK|F-\FK F|\,\FK[G].
\end{equation}
Fix a class and write $F_j=e^{w'\overline\tau_j}$ and
$t=|w'|\sigma/(2\pi r)\le1$. The exponential moments above and
$e^x\le1+x+x^2e^{|x|}/2$ imply
\[
 \FK F_j\le1+C_2t^2,\qquad
 \FK|F_j-\FK F_j|\le C_3t,\qquad \FK F_j\ge1.
\]
Iterating \eqref{eq:centered-mix} within the class bounds the logarithm
of the product expectation by $n(C_2t^2+\eps_K C_3t)$, where $n$
is its size. Apply H\"older over the $n_{\rm cl}\le2m$ classes with
$w'=n_{\rm cl}w$. The resulting bound is
\[
 C m w^2\sigma/r+C\eps_K|w|
 \le C_1\left(w^2(\sigma/r)^{1/2}
                 +|w|(\sigma/r)^{c_{\rm mix}/2}\right).
\]
Here $m\le2(r/\sigma)^{1/2}$. The stipulated bound on $w$ gives
$t\le(2/\pi)|w|(\sigma/r)^{1/2}\le1$.
\end{proof}

\begin{lemma}[Circle concentration]\label{lem:circle-concentration}
There are $C_S,K_S<\infty$ and $0<c_S\le1/2$, depending only on
$q$, such that for $0<\eta\le r/K_S$, every $\delta>0$, and
$|u|\le(r/\eta)^{1/4}/5$,
\begin{equation}\label{eq:circle-concentration}
 \log\FK_\delta e^{u\overline S_\eta^\mu}
 \le C_S\left(u^2(\eta/r)^{1/2}+|u|(\eta/r)^{c_S}\right).
\end{equation}
\end{lemma}
\begin{proof}
Put $\sigma_j=\eta2^{-j}$, $V_j=(\sigma_j/r)^{1/2}$,
$U_j=(\sigma_j/r)^{c_{\rm mix}/2}$ and
$P=\sum_{j\ge0}V_j^{1/2}\le7(\eta/r)^{1/4}$.
The exponents $p_j=PV_j^{-1/2}$ satisfy $\sum p_j^{-1}=1$.
Since $\overline S_\eta^\mu$ is the sum of the centered $Z_{\sigma_j}$,
H\"older and Lemma~\ref{lem:one-scale} give
\[
 \log\FK_\delta e^{u\overline S_\eta^\mu}
 \le C_1\sum_j\bigl(u^2p_j V_j+|u|U_j\bigr)
 =C_1\left(u^2P^2+|u|\sum_jU_j\right).
\]
The one-scale constraint holds because
$|u|PV_j^{1/2}\le7/5<\pi/2$. At fixed mesh only finitely many
summands are nonzero; any unused H\"older mass can be assigned to the
constant one. Take $c_S=c_{\rm mix}/2$ and sum the geometric series.
\end{proof}

\begin{lemma}[Quadratic remainder]\label{lem:quadratic}
There is a finite function $E'(b)$, depending only on $q$ and $b\ge0$,
such that $\FK_\delta e^{bZ_\sigma}\le E'(b)$ for all circles,
scales and meshes. If $\eta\le r$, then
\[
 \FK_\delta Q_\eta^\mu\le E'(1)\frac\eta{2r},\qquad
 \FK_\delta e^{aQ_\eta^\mu}\le E'(a\eta/(2r))\quad(a\ge0).
\]
As $\eta/r\to0$, uniformly in $\delta$, the exponential expectation
on the left tends to one, and every positive integer moment of
$Q_\eta^\mu$ tends to zero.
\end{lemma}
\begin{proof}
Jensen gives $e^{b\int n_\sigma\dd\mu}\le\int e^{bn_\sigma}\dd\mu$.
Each $n_\sigma(z)$ is bounded by the number of loops of diameter at
least $\sigma/2$ meeting $B(z,\sigma)$, to which
Corollary~\ref{cor:local-count} applies, with deterministic control at
the lowest lattice scales. This proves the first assertion. By
\eqref{eq:arc-mass},
\[
 Q_\eta^\mu\le\sum_{j\ge0}\frac{\sigma_j}{4r}Z_{\sigma_j},
 \qquad \sum_{j\ge0}\frac{\sigma_j}{4r}=\frac\eta{2r}.
\]
Convexity gives the exponential bound and the mean estimate.
These bounds provide all uniformly bounded higher moments. The
inequalities
\[
 \FK Q^n\le(\FK Q)^{1/2}(\FK Q^{2n-1})^{1/2},\qquad
 \FK(e^{aQ}-1)\le a(\FK Q^2)^{1/2}(\FK e^{2aQ})^{1/2}
\]
then give the two limits.
\end{proof}

\subsection{Proof of the restriction estimate}
\begin{proof}[Proof of Proposition~\ref{prop:small}]
The case $\phi=0$ is immediate. Put $r_* =\min r_i$,
$\|s\|_1=\sum_i|s_i|$, $\tau_0=\pi/2-\lambda$ and $t_0=\tau_0/2$.
On $[-t_0,t_0]$, $c(t)>0$ and
\begin{equation}\label{eq:log-expand}
 \log c(t)=-t\tan\lambda+h(t),\qquad
 |h(t)|\le C_h t^2,\qquad
 C_h=\tfrac12\sec^2(\lambda+t_0).
\end{equation}
Take $\eta\le\eta_0=\min(r_*/K_S,2\tau_0r_*/\|s\|_1)$.
Then \eqref{eq:arc-mass} gives $|t_\ell|\le t_0$ whenever
$\dia\ell<\eta$. Thus
\begin{equation}\label{eq:small-log}
 X_\eta:=\log A_\phi^{<\eta}
 =-\tan\lambda\,S_\eta^\phi+E_\eta,\qquad
 |E_\eta|\le C_h k\sum_i s_i^2Q_\eta^{\mu_i},
\end{equation}
where $S_\eta^\phi=\sum_i s_iS_\eta^{\mu_i}$.
Lemma~\ref{lem:center} makes its mean exactly zero, so
$S_\eta^\phi=\sum_i s_i\overline S_\eta^{\mu_i}$. H\"older and
Lemma~\ref{lem:circle-concentration} yield, for each fixed $u\in\R$
and all sufficiently small $\eta$,
\[
 \log\FK_\delta e^{uS_\eta^\phi}
 \le C_S\sum_i\left(ku^2s_i^2(\eta/r_i)^{1/2}
             +|us_i|(\eta/r_i)^{c_S}\right).
\]
Jensen supplies the matching lower bound one for the expectation.
Using $\cosh x-1\ge x^{2m}/(2m)!$, every even moment of
$S_\eta^\phi$ tends to zero uniformly in $\delta$, while
$\FK_\delta e^{a|S_\eta^\phi|}$ is bounded for each fixed $a$.
Lemma~\ref{lem:quadratic}, \eqref{eq:small-log}, and H\"older give
\begin{equation}\label{eq:log-moments}
 \sup_{\delta>0}\FK_\delta X_\eta^2\longrightarrow0,\qquad
 \sup_{\delta>0,\,0<\eta\le\eta_2(a)}
 \FK_\delta e^{a|X_\eta|}<\infty.
\end{equation}
In particular all fixed moments of $X_\eta$ tend to zero by
interpolation. Since $|e^X-1|^p\le|X|^pe^{p|X|}$,
Cauchy--Schwarz proves \eqref{eq:small-lp}.

For \eqref{eq:large-lp}, choose
$\eta_1\le\min(\eta_0,\eta_2(3p))$ and an open ball $B_R$
containing every charged circle. A loop missing $B_R$ has constant
index there, so its weight is one by neutrality. With
$M=(\cos\lambda)^{-1}$ and
$N=\#\{\ell:\dia\ell\ge\eta_1,\ \ell\cap B_R\ne\varnothing\}$,
we therefore have $|A_\phi^{\ge\eta_1}|\le M^N$.
Corollary~\ref{cor:local-count}, applied at lattice radius $R/\delta$
and relative diameter $\min(\eta_1/R,1)$, gives
$\sup_{\delta\le\eta_1/16}\FK_\delta M^{3pN}<\infty$.
The exact identity
\[
 A_\phi^{\ge\eta}
   =A_\phi^{\ge\eta_1}\exp(X_{\eta_1}-X_\eta)
 \qquad(0<\eta\le\eta_1)
\]
and H\"older prove \eqref{eq:large-lp}. Finally,
\[
 |\FK_\delta A_\phi-\FK_\delta A_\phi^{\ge\eta}|
 \le\bigl(\FK_\delta|A_\phi^{\ge\eta}|^2\bigr)^{1/2}
       \bigl(\FK_\delta|A_\phi^{<\eta}-1|^2\bigr)^{1/2},
\]
which proves \eqref{eq:restriction}. Only the small-loop factors were
logarithmed; large-loop factors may be negative or zero.
\end{proof}

\section{Fixed cutoffs and the continuum identity}\label{sec:continuum}

We now take $1\le q<4$. We take as given that the complete FK loop
collection converges to nested whole-plane $\CLE_\kappa$ in the spherical
matching topology \cite[Theorem~1.1(ii)]{openai-2026-223a}. This is a theorem
from a preprint that has not been refereed, and its proof is disputed, see
Section~\ref{sec:status}. We use the same conclusion
from \cite[Theorem~1.1(ii)]{openai-2026-223f} for the rounded drawing
in Section~\ref{sec:ratio}. Appendix~\ref{app:matching} gives an
equivalent separable metric and proves measurability of the loop
functionals. Thus along any sequence of meshes we may couple the
lattice and continuum collections so that spherical matchings have
errors tending to zero. The limit law is the standard nested
whole-plane CLE in this topology, as specified in the cited theorems.

\begin{lemma}[Fixed-diameter transfer]\label{lem:fixed-diameter}
For every $\phi$ in \eqref{eq:charges} and every $\eta>0$,
$\Pi_\eta(\Gamma)$ is almost surely a finite product of nonunit
factors, is integrable, and
\begin{equation}\label{eq:fixed-diameter}
 \lim_{\delta\downarrow0}\FK_\delta[A_\phi^{\ge\eta}]
   =\E[\Pi_\eta(\Gamma)].
\end{equation}
\end{lemma}
\begin{proof}
Fix an arbitrary sequence $\delta_j\downarrow0$ and a matching
coupling. Let $B_R$ contain the charged circles strictly.
We first record the almost sure properties needed for continuity.

For $a>0$, the count of loops with diameter $>a$ meeting an open
ball $B_R$ is lower semicontinuous under matching: these loops have
spherical diameter bounded away from zero, and each is eventually
matched to a loop retaining both strict properties. Fatou and
Corollary~\ref{cor:local-count} therefore give finite expected
counts in the limit, and all fixed exponential moments of these
counts. Enlarging $R$ and decreasing $a$ gives finiteness for loops
with diameter at least $\eta$ meeting $\overline B_R$.

There is almost surely no loop of any specified diameter $\eta$.
To see this, put
$a(R,\eta)=\Pp(\exists\ell:\ell\cap B_R\ne\varnothing,
\dia\ell=\eta)$. Scale invariance gives $a(sR,s\eta)=a(R,\eta)$.
If $a(1,\eta)>0$, then for each $s\in[1/2,1]$ the probability
that $s\eta$ is a diameter of a loop meeting $B_1$ is at least
$a(1,\eta)$. Summing over arbitrarily many distinct $s$ contradicts
the finite expected number of loops meeting $B_1$ with diameter at
least $\eta/2$. Hence $a(R,\eta)=0$ for every $R,\eta>0$.

The traces are $|\phi|$-null. Fix $z\in\C$ and $0<\rho<a/6$.
A lattice loop of diameter $>a$ coming within $\rho$ of $z$ has an
adjacent primal cluster reaching from distance at most $\rho+2\delta$
to distance at least $a/3$, after centering at a nearest lattice site.
The one-arm estimate \cite[Proposition~2.2, (2.4)]{duminil-copin-manolescu-2022}
bounds its probability by $C((\rho+2\delta)/a)^c$.
The corresponding strict loop event is open in the matching topology,
so portmanteau bounds its continuum probability by $C(\rho/a)^c$.
Letting $\rho\downarrow0$ and then $a\downarrow0$ along a sequence
shows that a fixed point belongs to no loop almost surely.
The joint trace set is Borel by Lemma~\ref{lem:borel}, so Fubini gives
$|\phi|(\bigcup\Gamma)=0$. Inversion and M\"obius invariance
\cite{gmq-2021} give the same assertion at infinity. Thus all
continuum loops are bounded. A loop missing $B_R$ now has constant
index on it, and its charge and nontrivial weight vanish by neutrality.

Fix an outcome with these properties. Let $\mathcal F$ be the finite
set of limit loops with diameter at least $\eta/4$ meeting $B_{R+1}$.
They are all contained in some $\overline B_A$. Every lattice loop
of diameter at least $\eta$ meeting $\overline B_R$ is eventually
matched into $\mathcal F$. Indeed it has points $p,p'$ with
$p\in\overline B_R$ and $|p-p'|=\eta/2$. Both points lie in the
fixed ball $\overline B_{R+\eta/2}$; their spherical distance is
bounded below. The loop is therefore matched, and the corresponding
points of its match are Euclidean-close to $p,p'$. Its match has
diameter at least $\eta/4$ and meets $B_{R+1}$.
Every loop in $\mathcal F$ is itself eventually matched.
Since this family is finite and bounded, spherical curve convergence
of these matches implies uniform Euclidean curve convergence.

For a matched pair $(\ell_j,\ell)$ in this family,
$\dia\ell_j\to\dia\ell\ne\eta$. If $z\notin\ell$, a
straight-line homotopy between sufficiently close parametrizations
avoids $z$; hence the absolute indices, and therefore the interior
indicators, agree eventually. Dominated convergence against
$|\phi|$, which gives no mass to the trace, yields
$\phi(\Int\ell_j)\to\phi(\Int\ell)$. All nonunit factors
of the two cutoff products are accounted for by these finitely many
pairs. It follows that $A_\phi^{\ge\eta}\to\Pi_\eta$ almost surely
in the coupling.

Finally $|A_\phi^{\ge\eta}|\le M^{N_\delta}$, where
$N_\delta$ counts loops of diameter at least $\eta\wedge R$
meeting the open ball $B_R$. Corollary~\ref{cor:local-count} gives
\[
 \sup_{\delta\le(\eta\wedge R)/16}\FK_\delta M^{2N_\delta}<\infty.
\]
This is uniform integrability. Integrability of $\Pi_\eta$ also
follows by Fatou from the strict count with diameter
$>(\eta\wedge R)/2$. Thus expectations converge. The sequence of
meshes was arbitrary, proving \eqref{eq:fixed-diameter}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:circle}]
Proposition~\ref{prop:lattice-electric} gives
$\FK_\delta A_\phi\to Z(\phi)=e^{-\sigma^2\Sigma(\phi)/2}$.
For every fixed $\eta>0$, Lemma~\ref{lem:fixed-diameter} gives the
cutoff limit. Therefore
\[
 |\E\Pi_\eta-Z(\phi)|
 \le\limsup_{\delta\downarrow0}
       |\FK_\delta A_\phi^{\ge\eta}-\FK_\delta A_\phi|,
\]
and the right-hand side tends to zero by
Proposition~\ref{prop:small}. This takes $\delta\downarrow0$ at fixed
$\eta$, then $\eta\downarrow0$, exactly as in the assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:electric}]
The logarithmic potential of $\mu_{y,\eps}$ at $z$ is
$-(2\pi)^{-1}\log\max(|z-y|,\eps)$. The mean-value property
therefore gives
\[
 \Sigma(\mu_{x_i,\eps},\mu_{x_j,\eps})
  =-\frac1{2\pi}\log|x_i-x_j|\quad(i\ne j),\qquad
 \Sigma(\mu_{x_i,\eps})=-\frac1{2\pi}\log\eps.
\]
Continuity gives the same formula at tangency. Substituting into
Theorem~\ref{thm:circle} gives \eqref{eq:electric}, with
$a=\sigma^2/(4\pi)$.
\end{proof}

\section{Comparing point-nesting truncations}\label{sec:point}

For this part it is convenient to use the tile coordinates of
\cite[Section~2]{openai-2026-223b}. Unit square tiles have alternating
primal and dual corners, with primal edges along tile diagonals.
The loops have a rounded, disjoint drawing, uniformly within a bounded
distance of the straight medial drawing. Physical coordinates are tile
coordinates divided by $n$. This is the square-lattice FK model after
a rotation and a scale change $\delta=\sqrt2/n$.
Write $\FK$ for the plane law in tile units. Let $u_1,u_2,u_3$ be
tile vertices with $u_i/n\to z_i$, distinct, and put
$a_n=\min_{i\ne j}|u_i-u_j|\asymp n$. Their parities are arbitrary.
For a loop enclosing $u$, set
$R_u(\ell)=\max_{z\in\ell}|z-u|$ and
$d_u(\ell)=\min_{z\in\ell}|z-u|$.

\subsection{Weights and one-point factors}
For $\varnothing\ne I\subsetneq\{1,2,3\}$ let $N_I$ count loops
enclosing exactly the marked sites in $I$. Write $\bar i$ for
$\{1,2,3\}\setminus\{i\}$ and let $v_I>0$ be fixed weights,
with $v_i=v_{\{i\}}$. Define
\begin{align*}
 W(v)&=\prod_Iv_I^{N_I},& C(v;u)&=\FK W(v),\\
 W^{(h)}(v)&=\prod_i v_i^{N_i^{\ge h}}v_{\bar i}^{N_{\bar i}},&
 W_h^A(v)&=\prod_i v_i^{N_i^{A,h}}v_{\bar i}^{N_{\bar i}^{A,h}}.
\end{align*}
Here $N_i^{\ge h}$ counts singleton loops with $R_{u_i}\ge h$;
$N_i^{A,h}$ counts singleton loops with $d_{u_i}\ge h$; and
$N_{\bar i}^{A,h}$ counts loops enclosing exactly $\bar i$ with
$d_{u_i}\ge h$. The superscript $A$ indicates the ball-separation
rule in \cite[Theorem~1.5]{acs-2021}. Put
\begin{align*}
 Z_i^h&=\#\{\ell\text{ enclosing exactly }u_i:
                   d_{u_i}(\ell)<h\le R_{u_i}(\ell)\},\\
 P_i^h&=\#\{\ell\text{ enclosing exactly }\bar i:
                   d_{u_i}(\ell)<h\}.
\end{align*}
The comparison starts from the exact identity
\begin{equation}\label{eq:two-truncations}
 W_h^A=W^{(h)}Y_h,\qquad
 Y_h=\prod_i v_i^{-Z_i^h}v_{\bar i}^{-P_i^h}.
\end{equation}

Fix the reference constant $b_0\in(1,2)$ of
\cite[Section~3.5]{openai-2026-223b}. About any tile vertex $u$ set
\begin{gather*}
 F_n(v)=\FK\left[v^{\#\{\ell\text{ enclosing }u:R_u\le b_0n\}}\right],\\
 F_{n,h}(v)=\FK\left[v^{\#\{\ell\text{ enclosing }u:h\le R_u\le b_0n\}}\right],\\
 Z^h(u)=\#\{\ell\text{ enclosing }u:d_u<h\le R_u\le b_0n\},\\
 \zeta_n(v,h)=
 \frac{\FK\left[v^{\#\{\ell\text{ enclosing }u:h\le R_u\le b_0n\}}
                          v^{-Z^h(u)}\right]}{F_{n,h}(v)},\qquad
 \Psi_n(v,h)=\frac{F_n(v)}{F_{n,h}(v)\zeta_n(v,h)}.
\end{gather*}
Translation and color-exchange invariance make these independent of
$u$ and its parity, and $\Psi_n(1,h)=1$.

\begin{proposition}[Local normalization]\label{prop:normalization}
For every fixed positive vector $v$,
\begin{equation}\label{eq:normalization}
 \lim_{\eps\downarrow0}\limsup_{n\to\infty}
 \left|\frac{C(v;u)}{\FK[W^A_{\eps n}(v)]
                   \prod_{i=1}^3\Psi_n(v_i,\eps n)}-1\right|=0.
\end{equation}
\end{proposition}

We prove this by showing that the crossing-loop correction $Y_h$
factorizes into the three $\zeta_n$ factors under the truncated tilt.
The argument requires moments under that tilt and locality for
truncated one-point laws.

\subsection{Uniform moments under the relevant tilts}
A loop weight $w$ takes values in $[m,M]$, where $0<m\le1\le M$,
has almost surely finitely many nonunit factors, and has integrable
product $\Pi_w$. Write
$\tP_w=\Pi_w\FK/\FK\Pi_w$ and $\tE_w$ for its expectation.
All weights below satisfy these conditions: their relevant loops cross
a fixed finite collection of medial edges, which also gives a
deterministic bound on the products at fixed $n$.

Fix $C_P$ sufficiently large and set
\begin{equation}\label{eq:patches}
 \rho=\min(a_n/C_P,n),\qquad P_j=B(u_j,\rho).
\end{equation}
The patches have disjoint larger collars and
$\rho\asymp n$, $\rho\le n<b_0n$. Let $X^{\rm ext}$ count
separating loops not contained in the patch of the single point they
enclose; every pair loop is included.

\begin{lemma}[Crossing moments for point weights]\label{lem:point-moments}
Suppose every relevant loop for $w$ encloses at least one of the
marked points. For every fixed $t\ge0$,
\begin{align}
 \tE_w e^{t(Z_i^h+P_i^h)}&\le C_t
       &&(64\sigma_{\min}\le h\le a_n/4),\label{eq:point-m1}\\
 \tE_w e^{tX^{\rm ext}}&\le C_t.\label{eq:point-m2}
\end{align}
For a single marked point, the analogous bound for $Z^h(u)$ holds
for $h\ge64\sigma_{\min}$. Under the untilted law, for every fixed
$\eps>0$,
\begin{equation}\label{eq:point-m3}
 \FK\exp\left(t\sum_i(N_i^{A,\eps n}+N_{\bar i}^{A,\eps n})\right)
 \le C(t,\eps)
\end{equation}
for all sufficiently large $n$. Constants may depend on the limit
configuration and $M/m$, but not on $n,h$ in the indicated ranges.
\end{lemma}
\begin{proof}
Use the strand counts $X_y^\sigma$ of Appendix~\ref{app:crossing} on
the family
\[
 \calG=\{(y,\sigma):\sigma\ge\sigma_{\min},\
 \sigma\in2^\Z,\ y\in\sigma\Z^2,\ |y-u_k|\ge32\sigma\ \forall k\}.
\]
This family is $w$-good: a relevant loop meeting $B_y(2\sigma)$
encloses some $u_k$, and its diameter is at least
$|y-u_k|-2\sigma\ge30\sigma$. It is descending in the sense of
Lemma~\ref{lem:tilted}, since a centre within $9\sigma$, followed
by one within $2.2\sigma$, remains at distance at least
$(32-11.2)\sigma\ge32\sigma/8$ from all marks. The same argument
works with one mark. The similarity of tile coordinates and the
bounded rounding displacement change only the absolute lower-scale
constant $\sigma_{\min}$.

A loop enclosing $u_k$ with $|y-u_k|>2\sigma$ and meeting
$B_y(\sigma)$ must cross $A_y(\sigma,2\sigma)$. Charge it to a
crossing strand there. For $Z_i^h$, cover $\partial B(u_i,h)$ by
balls centred on the grid of scale $\sigma_h$, the largest power of
two at most $h/64$. Only a bounded number of centres is needed and
all pairs lie in $\calG$. A loop counted by $P_i^h$ reaches from
$B(u_i,h)$ to distance at least $a_n$ from $u_i$, because it
encloses another marked point. Charge it instead at
$\partial B(u_i,a_n/4)$, again to a bounded number of good pairs.

For the other two counts, cover dyadic annuli
$A(u_i;r,2r)$, $r_*\le r\le a_n/4$, by a bounded number of balls
of radius $\sigma_r\asymp r/64$. Add a bounded grid cover, at
scale comparable to $a_n/256$, of the segments $[u_i,u_j]$ outside
$\bigcup_k B(u_k,a_n/4)$. Every separating loop not contained in
a ball $B(u_i,r_*)$ meets one of these annuli or one of these
segments and is charged to a good strand count. For $X^{\rm ext}$,
take $r_* =\rho/4$; each counted loop has diameter at least $\rho$,
so none can lie in such a small ball. There are only
$O(1+\log(a_n/\rho))=O(1)$ pairs. For the ball-truncated count take
$r_*=h$: no counted loop is contained in any $B(u_k,h)$, and the
number of pairs is $O(1+\log(a_n/h))$. At $h=\eps n$ this is
bounded independently of $n$.

Lemma~\ref{lem:tilted}, with weight-ratio bound enlarged to include
$e^t$, and H\"older over these finitely many strand counts prove
the assertions. The H\"older exponents may depend on $\eps$ in
\eqref{eq:point-m3}; no uniformity as $\eps\downarrow0$ is claimed.
\end{proof}

In particular there are $0<c_0<C_0<\infty$ such that
\begin{equation}\label{eq:zeta-bounds}
 c_0\le\zeta_n(v,h)\le C_0,\qquad
 c_0\le\tE^{(h)}Y_h\le C_0,
\end{equation}
where $\tP^{(h)}=W^{(h)}\FK/\FK W^{(h)}$. The upper bounds follow
from \eqref{eq:point-m1}; the lower bounds follow from Jensen.

\subsection{Locality after removing an inner nest}
A circuit state $\gamma$ about $u$ is the wired FK law inside a
surrounding open primal circuit, or an open dual circuit if $u$ is
dual. A plane reference state of size $R$ counts enclosing loops with
$R_u\le R$. We use the screens and geometric levels
$r_j=r_0K^j$ of \cite[Section~3]{openai-2026-223b}, and take the estimates
of that section as given, see Section~\ref{sec:status}.
Under the full one-point tilt write $\Pp_{\gamma,v}$, and under
the tilt retaining only counted loops with $R_u\ge h$ write
$\Pp_{\gamma,v,\ge h}$. If $S_h$ counts the omitted loops, then
\begin{equation}\label{eq:tilt-density}
 \frac{\dd\Pp_{\gamma,v,\ge h}}{\dd\Pp_{\gamma,v}}
   =\frac{v^{-S_h}}{Q_h(\gamma)},\qquad
 Q_h(\gamma)=\E_{\gamma,v}v^{-S_h}.
\end{equation}
Call $\Phi$ \emph{$h$-local} if it agrees in two configurations
that agree inside any common open circuit surrounding $B(u,h)$,
with the same color convention. In particular $S_h$ is $h$-local.

\begin{lemma}[Truncated locality]\label{lem:locality}
Fix a compact $V\subset(0,\infty)$ and $\kappa_0\ge1$. There
are $C,c>0$ and a function $\theta(h,x)\to0$ as $h\to\infty$
and $x\downarrow0$ such that for two circuit or plane states about
the same site, of sizes $R,R'$ with
$\kappa_0^{-1}\le R/R'\le\kappa_0$, every $v\in V$,
$r_0\le h\le R/C$, and every real $h$-local $\Phi$,
\begin{align}\label{eq:locality}
 |\E_{\gamma,v,\ge h}\Phi-\E_{\gamma',v,\ge h}\Phi|
 &\le C(h/R)^c(\|\Phi\|_\gamma+\|\Phi\|_{\gamma'})\notag\\
 &\quad+\theta(h,h/R)|\E_{\gamma',v,\ge h}\Phi|,
\end{align}
where $\|\Phi\|_\gamma=(\E_{\gamma,v,\ge h}\Phi^2)^{1/2}$.
The function $\theta$ may be chosen nondecreasing in its second argument.
\end{lemma}
\begin{proof}
We use the full-tilt coupling and continuation-quotient estimates of
\cite[Proposition~3.1, (3.4), and Section~3.3]{openai-2026-223b}.
The coupling advances the chain at the higher remaining level by
its own regeneration kernel. At equal levels it uses a coupling
of the two next-step kernels, with a common part and normalized
residuals. Consequently each chain has its own one-step kernel
conditional on the \emph{joint} past. Each is therefore a regeneration
chain in that filtration, including at stopping times. Once they
meet at a common screen, the continuations can be taken identical.
This observation permits conditional expectations at the stopping
time below without imposing an extra independence assumption.

Put $l=\operatorname{level}(R)-\operatorname{level}(h)$ and choose
$2\le J\le l/2$. Let $\tau$ be the first time the first chain
reaches level at most $\operatorname{level}(h)+J$, and let $T$
be the event that its stopping screen $\sigma_\tau$ has level at
least $\operatorname{level}(h)+1$. Let $\mathrm{Succ}$ be the
event that the chains meet at a screen above level
$\operatorname{level}(h)+J$. Construct the source coupling with
target radius $s=r_{\operatorname{level}(h)+J+2}$. Its success
occurs before that radius is reached, so
\begin{equation}\label{eq:full-failure}
 \Pp(\mathrm{Succ}^c)\le C(K^{J+2}h/R)^c.
\end{equation}
The event $\mathrm{Succ}^c$ is known from the joint history by
the first chain's arrival at $\sigma_\tau$: it cannot later meet
above the level just crossed.

On $T$, all loops counted before $\tau$ have radius greater than
$h$. Regeneration in the joint filtration gives
\[
 \E[v^{-S_h}\mid\text{joint history to }\tau]=Q_h(\sigma_\tau).
\]
The typical-stop estimates in the proof of
\cite[(3.14)]{openai-2026-223b} assert that, for a scale-dependent
$q_h>0$,
\begin{gather*}
 \Pp_{\gamma,v}(T^c)+\Pp_{\gamma,v,\ge h}(T^c)\le Ce^{-cJ},\\
 e^{-C(J+1)}\le Q_h(\sigma_\tau)/q_h\le e^{C(J+1)}
 \quad\text{on }T.
\end{gather*}
In particular $Q_h(\gamma)\ge\tfrac12e^{-C(J+1)}q_h$ for
large enough $J$. The failure probability after reweighting is thus
\begin{align}\label{eq:weighted-failure}
 \widehat p
 &=\frac{\E[v^{-S_h}\one_{\mathrm{Succ}^c}]}{Q_h(\gamma)}\notag\\
 &\le Ce^{-cJ}+Ce^{2CJ}(K^Jh/R)^c.
\end{align}
The same estimate holds for the second chain. Choose
$K^J\asymp(R/h)^{\theta_0}$, with $\theta_0>0$ small enough that
$2C\theta_0/\log K<c(1-\theta_0)/2$. Both reweighted failure
probabilities are then at most $C(h/R)^{c'}$.

On success, the two configurations agree inside a circuit containing
$B(u,h)$, so $\Phi v^{-S_h}$ agrees. On failure Cauchy--Schwarz
under the reweighted law gives an error at most
$Q_h(\gamma)\|\Phi\|_\gamma\widehat p^{1/2}$ for the first
chain, and the corresponding expression for the second. Divide by
$Q_h(\gamma)$ and use
\cite[(3.4)]{openai-2026-223b}, which gives
$Q_h(\gamma')/Q_h(\gamma)=1+o(1)$ uniformly over comparable
states and $v\in V$, as $h\to\infty$ and $h/R\to0$.
Taking the supremum of the absolute quotient error over $h/R\le x$
defines a nondecreasing $\theta(h,x)$ and proves \eqref{eq:locality}.
The finitely bounded range of $R/h$ is absorbed into $C$.
\end{proof}

\subsection{Decoupling the crossing loops}
\begin{proposition}[Crossing-loop factorization]\label{prop:crossers}
For the truncated multipoint tilt,
\begin{equation}\label{eq:crossers}
 \lim_{\eps\downarrow0}\limsup_{n\to\infty}
 \left|\tE^{(\eps n)}Y_{\eps n}
                  -\prod_i\zeta_n(v_i,\eps n)\right|=0.
\end{equation}
\end{proposition}
\begin{proof}
Set $h=\eps n$. In each patch \eqref{eq:patches}, explore inward
to the first open stopping circuit $\gamma_j$ with the clear collars
of \cite[Section~3.2]{openai-2026-223b}. Let $L_j$ be the number
of trial bands inspected and $G_L=\{L_j\le L, j=1,2,3\}$.
On $G_L$, the screens lie in their patches and have inradius at least
$c_1\rho K^{-L}$.

Given the screens and all exterior edges, the FK domain Markov
property makes their interiors independent wired FK configurations.
Every loop is inside one screen or outside them all, and an inside
loop encloses no mark other than the screen's centre. The weight
therefore factors as an exterior factor times
$\prod_jv_j^{N_{\gamma_j}^{\ge h}}$. Under $\tP^{(h)}$ the
conditional interior laws are exactly
$\Pp_{\gamma_j,v_j,\ge h}$.

The first-screen waiting time has an exponential tail under the
auxiliary local tilt
\[
 U^{(h)}=\prod_jv_j^{\#\{\ell\text{ enclosing }u_j:
                                 \ell\subset P_j, R_{u_j}\ge h\}},
\]
by the thresholded patch-search estimate in
\cite[p.~17, proof of Proposition~3.2]{openai-2026-223b}. Its constants
are uniform over $\rho/a_n$ in a fixed compact subinterval of
$(0,1/C_P]$, which includes \eqref{eq:patches}. With
$K_v=\max_I\max(v_I,v_I^{-1})$ and $h\le\rho$,
\[
 K_v^{-X^{\rm ext}}\le W^{(h)}/U^{(h)}\le K_v^{X^{\rm ext}}.
\]
Lemma~\ref{lem:point-moments}, Cauchy--Schwarz and Jensen transfer
the waiting-time tail to $\tP^{(h)}$:
\begin{equation}\label{eq:screen-tail}
 \tP^{(h)}(G_L^c)\le Ce^{-cL}.
\end{equation}
For example the change-of-measure denominator is bounded below by
\[
 \E_{U^{(h)}}K_v^{-X^{\rm ext}}\ge
 K_v^{-\E_{U^{(h)}}X^{\rm ext}}\ge c>0.
\]
The bad-event contribution satisfies
$|\tE^{(h)}Y_h\one_{G_L^c}|\le Ce^{-cL/2}$ by
\eqref{eq:point-m1}.

Fix $L$ and then take $\eps$ sufficiently small that the screens
on $G_L$ surround $B(u_i,C_*h)$, where $C_*$ is the constant in
Lemma~\ref{lem:locality}. Then $P_i^h=0$, and $Z_i^h$ is
computed inside $\gamma_i$. It equals the one-point $Z^h(u_i)$:
all inside loops have $R_{u_i}<\rho\le n<b_0n$. Conditional
factorization gives
\[
 \tE^{(h)}[Y_h\one_{G_L}]
   =\tE^{(h)}\left[\one_{G_L}\prod_i g_i(\gamma_i)\right],\qquad
 g_i(\gamma)=\E_{\gamma,v_i,\ge h}v_i^{-Z^h(u_i)}.
\]
The observable $\Phi_i=v_i^{-Z^h(u_i)}$ is $h$-local.
The plane reference state of size $b_0n$ has expectation
$\zeta_n(v_i,h)$. On $G_L$ its size and the screen's size are
comparable, with comparison constant depending on $L$, and
$h/R\le C_r\eps K^L$. Lemma~\ref{lem:locality} yields
\begin{align*}
 |g_i(\gamma_i)-\zeta_n(v_i,h)|
 &\le C_L(C_r\eps K^L)^c
       (\|\Phi_i\|_{\gamma_i}+\|\Phi_i\|_{\rm ref})\\
 &\quad+\theta_L(\eps n,C_r\eps K^L)\zeta_n(v_i,h).
\end{align*}
Average on $G_L$. Conditional Jensen and
Lemma~\ref{lem:point-moments} bound the averaged screen norms,
the reference norms and fourth moments of $g_i$ uniformly. Thus the
$L^1$ error is at most
\[
 \eta_L(\eps,n)=C_L(\eps K^L)^c
                  +C\theta_L(\eps n,C_r\eps K^L),\qquad
 \lim_{\eps\downarrow0}\limsup_n\eta_L(\eps,n)=0.
\]
Interpolation gives an $L^2$ error at most $C\eta_L^{1/4}$.
Telescoping the product and applying H\"older with the fourth-moment
bounds gives
\[
 \left|\tE^{(h)}[\one_{G_L}\prod_i g_i]
       -\prod_i\zeta_n(v_i,h)\tP^{(h)}(G_L)\right|
 \le C\eta_L^{1/4}.
\]
Together with \eqref{eq:screen-tail} and \eqref{eq:zeta-bounds},
the total error is at most $Ce^{-cL/2}+C\eta_L^{1/4}$.
Take $n\to\infty$, then $\eps\downarrow0$, then $L\to\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:normalization}]
Pass first to one of the at most eight fixed-parity subsequences.
By \cite[Proposition~3.2 and (3.18)]{openai-2026-223b},
\[
 \mathcal C_n=\frac{C(v;u)}{\prod_iF_n(v_i)}\in[c,C],\qquad
 \mathcal C_{n,\eps}=\frac{\FK W^{(\eps n)}}{\prod_iF_{n,\eps n}(v_i)},
 \qquad
 \lim_{\eps\downarrow0}\limsup_n
      |\mathcal C_{n,\eps}-\mathcal C_n|=0.
\]
Consequently $\mathcal C_{n,\eps}/\mathcal C_n=1+o(1)$ in this
ordered limit. Identity \eqref{eq:two-truncations},
Proposition~\ref{prop:crossers}, and the positive lower bounds in
\eqref{eq:zeta-bounds} imply
\[
 C(v;u)=(1+o(1))\FK W^{(h)}\prod_i\frac{F_n(v_i)}{F_{n,h}(v_i)}
        =(1+o(1))\FK W_h^A\prod_i\Psi_n(v_i,h).
\]
The factors $\Psi_n$ are parity independent. Combining the finitely
many subsequences proves \eqref{eq:normalization} for arbitrary parities.
\end{proof}

\section{The fixed-ball limit and exact cancellation}\label{sec:ratio}

The local factors in Proposition~\ref{prop:normalization} need no
asymptotic evaluation. To cancel them, we first pass the
ball-truncated expectations to CLE at a fixed positive radius.

\begin{lemma}[Fixed-ball transfer]\label{lem:fixed-ball}
For each distinct triple $z=(z_1,z_2,z_3)$ there is a countable set
$E(z)\subset(0,\infty)$ such that, if
\[
 \eps\notin E(z),\qquad
 0<\eps<\tfrac14\min_{i\ne j}|z_i-z_j|,
\]
then for every positive weight vector $v$,
\begin{equation}\label{eq:ball-transfer}
 \FK[W^A_{\eps n}(v;u)]\longrightarrow A_\eps(v;z)\in(0,\infty).
\end{equation}
Here $A_\eps(v;z)$ is the expectation in nested whole-plane
$\CLE_\kappa$ of the product assigning $v_i$ to loops enclosing
exactly $z_i$ with $d_{z_i}\ge\eps$, and $v_{\bar i}$ to loops
enclosing exactly the other two points with $d_{z_i}\ge\eps$.
Enclosure means nonzero winding number. For IJS weights
$v_i=v_{\bar i}=n_i/\sqrt q$, this is the expectation of
$\prod_i(n_i/\sqrt q)^{X_\eps(z_i)}$ in
\cite[Theorem~1.5]{acs-2021}, where $X_\eps(z_i)$ counts loops
separating the open ball $B(z_i,\eps)$ from the other two points.
\end{lemma}
\begin{proof}
The loop-limit theorem \cite[Theorem~1.1(ii)]{openai-2026-223f}
and Appendix~\ref{app:matching} allow a matching coupling after
rescaling by $n$. The rounded and straight drawings differ by
$O(n^{-1})$ uniformly under corresponding parametrizations, so they
converge to the same collection law.
As proved in Lemma~\ref{lem:fixed-diameter}, fixed points and infinity
lie on no limit loop almost surely. The limit has only finitely many
loops above any positive spherical diameter cutoff.

For each $m$ let $D_m$ be the finite random set of numbers
$d_{z_i}(\ell)$, $i\le3$, for separating loops of spherical diameter
at least $1/m$. The set of $\eps$ with
$\Pp(\eps\in D_m)>1/k$ is finite. Indeed choose $j$ so that
$\Pp(\#D_m\ge j)<1/(2k)$. For any finite set $F$ of such $\eps$,
\[
 \sum_{\eps\in F}\Pp(\eps\in D_m,\#D_m<j)\le j,
\]
while each summand is greater than $1/(2k)$. Thus $\#F<2kj$.
Taking the union over $m,k$ gives a countable exceptional set $E(z)$.

Fix $\eps$ outside it. Every loop counted by the functional has
Euclidean diameter at least $\eps$ and meets one of the segments
joining the marked points. Its spherical diameter is therefore
bounded below by a positive deterministic constant, by
Lemma~\ref{lem:borel}. This also holds for lattice marked points
near $z_i$. All counted loops are eventually matched into a fixed
finite set of limit loops. These loops are bounded, so their matched
curves converge uniformly in Euclidean distance. Winding numbers
at the moving points $u_i/n\to z_i$ are stable, and
\[
 d_{u_i/n}(\ell_n)\longrightarrow d_{z_i}(\ell)\ne\eps
\]
for each relevant limit loop. Hence the inclusion rule for every
factor is eventually constant. The rounded lattice curves are simple,
so their winding values at the three marks lie in $\{0,s_n\}$,
$s_n=\pm1$; the limit winding values inherit this property. Thus
the rule is exactly the CLE ball-separation rule, including for pair
loops. Multiplicities are preserved by the matchings.

The resulting products converge almost surely in the coupling.
With $K_v=\max_I\max(v_I,v_I^{-1})$ and
$\mathcal N_h=\sum_i(N_i^{A,h}+N_{\bar i}^{A,h})$,
Lemma~\ref{lem:point-moments} gives
\[
 \sup_{n\ge n_0(\eps)}\FK[(W^A_{\eps n})^2]
 \le\sup_n\FK K_v^{2\mathcal N_{\eps n}}<\infty.
\]
Uniform integrability proves \eqref{eq:ball-transfer} and finiteness.
The limit product is positive and has finitely many factors, so its
expectation is positive. Alternatively, Jensen bounds the lattice
expectations below by $K_v^{-\FK\mathcal N_{\eps n}}\ge c(\eps)>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ijs}]
Work first in tile coordinates. At the triple $u$, give singleton
and complementary pair loops the weights $v_i=v_{\bar i}=n_i/\sqrt q$.
Choose a third reference point $\omega_3$ different from
$\omega_1,\omega_2$, with tile approximations $w_3/n\to\omega_3$.
For each $i$ define a weight vector at $(w_1,w_2,w_3)$ by
\[
 v^{(i)}_{\{1\}}=v^{(i)}_{\{2\}}
  =v^{(i)}_{\{1,3\}}=v^{(i)}_{\{2,3\}}=n_i/\sqrt q,
 \qquad v^{(i)}_{\{3\}}=v^{(i)}_{\{1,2\}}=1.
\]
A loop separates $w_1$ and $w_2$ exactly when it encloses one of
$\{1\},\{2\},\{1,3\},\{2,3\}$. Therefore the exact identity
$G_2(n_i)=C(v^{(i)};w)$ holds for every position of $w_3$.

Apply Proposition~\ref{prop:normalization} to the numerator and
all three denominator factors, with the same $h=\eps n$. Since
$\Psi_n$ depends only on $(v,h,n)$ and $\Psi_n(1,h)=1$,
\begin{align}\label{eq:exact-cancel}
 \frac{G_3}{\sqrt{\prod_iG_2(n_i)}}
 &=(1+o(1))
 \frac{\FK W^A_{\eps n}(v;u)\prod_i\Psi_n(n_i/\sqrt q,\eps n)}
 {\sqrt{\prod_i\bigl(\FK W^A_{\eps n}(v^{(i)};w)
                             \Psi_n(n_i/\sqrt q,\eps n)^2\bigr)}}\notag\\
 &=(1+o(1))
 \frac{\FK W^A_{\eps n}(v;u)}
 {\sqrt{\prod_i\FK W^A_{\eps n}(v^{(i)};w)}}.
\end{align}
The errors have the meaning $\lim_{\eps\downarrow0}\limsup_n|o(1)|=0$.
This equality is the normalization cancellation; no limit of an
individual $\Psi_n$ has been taken.

Let $\eps\downarrow0$ outside the union of the two countable
exceptional sets in Lemma~\ref{lem:fixed-ball}. At each such fixed
$\eps$, the quotient on the second line has the limit
\[
 \frac{A_\eps(v;z)}{\sqrt{\prod_iA_\eps(v^{(i)};\omega)}}.
\]
The continuum formula \cite[Theorem~1.5, (1.11)]{acs-2021} states
\begin{align*}
 \eps^{-\sum_i\Delta_i}A_\eps(v;z)
   &\longrightarrow C_3(\Delta_1,\Delta_2,\Delta_3)
                         \prod_{i<j}|z_i-z_j|^{-2\Delta_{ij}},\\
 \eps^{-2\Delta_i}A_\eps(v^{(i)};\omega)
   &\longrightarrow C_3(\Delta_i,\Delta_i,0)
                          |\omega_1-\omega_2|^{-2\Delta_i}.
\end{align*}
In the second formula the third weight is $\sqrt q/\sqrt q=1$,
so $P_3=P_0$ and $\Delta_3=0$. The constants $C_3$ are positive
and finite in the range $n_i\in(0,2]$ by
\cite[Theorem~8.3, Lemma~8.4, and (8.9)]{acs-2021}.
All powers of $\eps$ cancel, and
\cite[(1.12)]{acs-2021} identifies
\[
 \frac{C_3(\Delta_1,\Delta_2,\Delta_3)}
      {\sqrt{\prod_iC_3(\Delta_i,\Delta_i,0)}}
   =C_b^{\DOZZ}(\widehat\alpha_1,\widehat\alpha_2,\widehat\alpha_3).
\]
The ordered error in \eqref{eq:exact-cancel} squeezes the limsup
and liminf of the original lattice ratio to the same value.

Finally the right-hand side of \eqref{eq:ijs} is invariant under
simultaneous similarities of the insertion and reference points,
since $\sum_{i<j}\Delta_{ij}=\frac12\sum_i\Delta_i$.
The tile-to-square-lattice similarity therefore leaves it unchanged.
The argument applies along every mesh sequence, with the finitely
many parity choices handled as in
Proposition~\ref{prop:normalization}. This proves the stated
square-lattice limit.
\end{proof}

When $(\omega_1,\omega_2)=(z_1,z_2)$, the geometric factor simplifies
to $|z_1-z_2|^{2\Delta_3}|z_1-z_3|^{-2\Delta_{13}}
|z_2-z_3|^{-2\Delta_{23}}$. If one writes
$n_i=2\cos(t_i+\lambda)$ in the positive-weight interval, then
\[
 \Delta_i=\frac{t_i(t_i+2\lambda)}{2\pi(\pi-\lambda)}.
\]
This identity relates the exponent conventions, but the constant in
Theorem~\ref{thm:ijs} comes from the continuum three-point formula,
not from the neutral circle identity.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical arguments and
with drafting and editing the manuscript. The checks by AI agents were informal.

\appendix
\section{Crossing tails and tilted moments}\label{app:crossing}

This appendix supplies the loop-count estimates used above. We work
in lattice units, with $1\le q\le4$. RSW estimates are uniform in
boundary conditions \cite[Theorem~2.1]{duminil-copin-manolescu-2022}.
Write $A_z(r,R)=B_R(z)\setminus B_r(z)$ and
$\Lambda_r(z)=z+[-r,r]^2$.

\begin{lemma}[Superexponential crossing tail]\label{lem:tail}
There are $c,C>0$, depending only on $q$, such that for every
$z\in\R^2$, $\rho\ge1$, and $k\ge1$, the number $X$ of
distinct medial loops meeting both $B_\rho(z)$ and
$\C\setminus B_{2\rho}(z)$ satisfies
\begin{equation}\label{eq:tail}
 \Pp\bigl(X\ge k\mid\text{edges outside }A_z(\rho,2\rho)\bigr)
 \le C e^{-ck\log k}.
\end{equation}
The estimate holds for any FK law in a graph containing
$B_{2\rho}(z)$ and any boundary condition.
It also holds, with changed constants, for the number of crossing
strands of the annulus, and conditionally on the edges outside
$A_z(\rho+1,2\rho-1)$ when the strands are counted in the full
annulus and $\rho$ exceeds an absolute constant.
\end{lemma}
\begin{proof}
First consider a lattice-aligned box annulus
$A=\Lambda_{s_2}(y)\setminus\Lambda_{s_1}(y)$, with
$s_1\ge1$ and $1.9s_1\le s_2\le2s_1$. Let $N(A)$ count
the crossing clusters of the configuration restricted to the edges
of $A$, without identifying them through exterior boundary wiring.
We claim that, for a uniform $c_2>0$,
\begin{equation}\label{eq:geom-clusters}
 \Pp(N(A)\ge j\mid\text{outside }A)\le(1-c_2)^j.
\end{equation}
This is the RSW exploration argument behind
\cite[(3.3), proof of Lemma~3.2]{duminil-copin-manolescu-2022}.
Explore the clusters meeting the inner boundary, in a fixed order,
including their closed edge boundaries. Once the $j$th crossing
cluster is completed, any further crossing uses only the unrevealed
edges $U$. Domain Markov gives an FK law on $U$, free on newly
exposed internal boundaries; wiring all portions on $\partial A$
dominates its boundary condition. Comparison with the fully wired
law on $A$ bounds the chance of another crossing by the fully wired
chance of a crossing of $A$. Four long-way dual crossings in
rectangles inside $A$ form a dual separating circuit. RSW in slightly
enlarged rectangles and FKG for decreasing events bound their joint
probability below by $c_2>0$, uniformly in scale and boundary
condition. The rectangles can be chosen with fixed aspect ratios
for every $s_2/s_1\in[1.9,2]$. Successive conditioning proves
\eqref{eq:geom-clusters}. Distinct crossing interface arcs alternate
primal and dual sectors, so $n$ crossing loops force at least $n$
restricted crossing clusters. For $n$ crossing strands the bound is
at least $n/2$.

We now place many independent-in-location tests across the round
annulus. Deterministically $X\le60\rho$, so assume $k\le60\rho$.
Fix a large constant $B\ge2640$ and put $m=\lfloor k/B\rfloor$.
Let $J$ be the largest integer with $2^J J\le m/400$. For $m$
above a fixed threshold, $J\ge\frac12\log_2m$ and $J\ge2$;
smaller $m$ can be absorbed into the constant in \eqref{eq:tail}.
For $1\le j\le J$, take the circle of radius
$\rho_j=\rho(1.2+0.6j/J)$ and cut it into
$m_j=\lfloor m/2^j\rfloor$ equal arcs $D$.
Their lengths satisfy
\[
 2^j\rho/m\le |D|\le30\,2^j\rho/m.
\]
At each arc midpoint $y_D$, place the box annulus with inner radius
$|D|$ and outer radius $2|D|$. Since $m\le\rho/44$, its scales
exceed $44$. Replace it by the lattice annulus centered at a nearest
lattice point $y_D'$ with radii
$s_1=\lceil|D|+1/2\rceil$ and $s_2=\lfloor2|D|-1/2\rfloor$.
The inner box contains the original inner box, the outer box is
inside the original outer box, and $1.9\le s_2/s_1<2$.
Every curve crossing the original annulus therefore crosses this
lattice annulus.

The outer boxes have radius at most $0.15\rho/J$, whereas the
transversals are separated by $0.6\rho/J$. Thus boxes from different
levels are disjoint, all lie strictly inside $A_z(\rho,2\rho)$,
and the arcs of each level can be partitioned into an absolute
number $c_0$ of classes whose boxes are pairwise disjoint.
On $\{X\ge k\}$ choose one crossing point of each of $k$ loops
on a given transversal. A loop through an arc has diameter at least
$\rho>6|D|$ and hence crosses its attached annulus. If $n_D$ points
are assigned to $D$, its restricted crossing count $N_D$ is at
least $n_D$. Some class therefore has $\sum N_D\ge k/c_0$.
By \eqref{eq:geom-clusters} and successive conditioning on the
disjoint boxes, these counts are dominated by at most $m_j$
independent geometric random variables. The conditional probability
of the level event is bounded by
\[
 c_0\binom{\lceil k/c_0\rceil+m_j}{m_j}(1-c_2)^{k/c_0}
 \le c_0\exp\{k(\epsilon(B)-c_3)\},
\]
where $c_3>0$ and $\epsilon(B)\to0$ as $B\to\infty$.
Fix $B$ so that $\epsilon(B)\le c_3/2$. The $J$ levels use
disjoint sets of edges, so successive conditioning gives
$(c_0e^{-c_3k/2})^J\le e^{-ck\log k}$.

For strands the same construction uses the factor $1/2$ in the
cluster bound and changes only constants. The boxes have room away
from both boundary circles, so they remain in the annulus shrunk
by one lattice step. This proves the last conditional version.
\end{proof}

\begin{corollary}[Local macroscopic-loop counts]\label{cor:local-count}
For $0<\eta\le1$ and $r\ge16/\eta$, let $Y$ count loops of
diameter at least $\eta r$ meeting the open ball $B_r(z)$.
Then
\[
 \Pp(Y\ge k\mid\text{edges outside }B_{2r}(z))
 \le C_\eta e^{-c_\eta k\log k}.
\]
In particular every fixed exponential moment is bounded uniformly
over $r,z$ and the exterior boundary data.
\end{corollary}
\begin{proof}
For a point $p$ of such a loop in $B_r(z)$, choose the nearest
centre in the grid of mesh $\eta r/16$. The loop crosses the
annulus about this centre with radii $\eta r/16$ and $\eta r/8$.
There are $O(\eta^{-2})$ possible centres, and all their annuli
lie in $B_{2r}(z)$. If $Y\ge k$, one such annulus is crossed by
at least $c\eta^2k$ loops. Apply Lemma~\ref{lem:tail} and a union
bound.
\end{proof}

\subsection{A moment bound stable under loop weights}
Draw loops disjointly by separating their bounces. A crossing strand
of $A_y(\sigma,2\sigma)$ is a maximal subarc of one loop in its
closure that meets both boundary circles. Let $X_y^\sigma$ count
these strands, with $\sigma\ge\sigma_{\min}$ for a sufficiently
large absolute constant. This count depends only on edges within
one lattice step of the annulus.

For a loop weight $w\in[m,M]$ as in Section~\ref{sec:point}, put
$Q=M/m$. Call $(y,\sigma)$ \emph{good} if every relevant loop
meeting $B_y(2\sigma)$ has diameter at least $30\sigma$.
A family $\calG$ of good pairs is \emph{descending} if, whenever
$(y,\sigma)\in\calG$ and $y''\in\sigma\Z^2$ with
$|y''-y|\le9\sigma$, either $(y'',\sigma)\in\calG$, or every
pair $(y''',\sigma/8)$ with
$y'''\in(\sigma/8)\Z^2$ and $|y'''-y''|\le2.2\sigma$ is in
$\calG$; pairs below $\sigma_{\min}$ need not be included.

\begin{lemma}[Tilted exponential moments]\label{lem:tilted}
For every integer $j\ge1$ there is $C_j=C(j,q,Q)<\infty$ such
that for every loop weight of ratio at most $Q$, every descending
family $\calG$ of good pairs, and every $(y,\sigma)\in\calG$,
\begin{equation}\label{eq:tilted-moment}
 \tE_w Q^{jX_y^\sigma}\le C_j.
\end{equation}
\end{lemma}
\begin{proof}
For $Q=1$ the assertion is immediate. Suppose $Q>1$. Fix a good
pair and condition on all edges $\xi$ outside
$A_y(\sigma+1,2\sigma-1)$. A loop not meeting the full annulus
$A_y(\sigma,2\sigma)$ is unchanged by resampling its interior
edges. Every relevant loop that does meet it has diameter at least
$30\sigma$ and therefore contains a crossing strand of
$A_y(4\sigma,12\sigma)$, wholly in the fixed exterior.
Let $X^+(\xi)$ count those exterior strands. For every interior
configuration $\omega$ the weight factors as
\[
 \Pi_w(\xi,\omega)=\Pi^0(\xi)r(\xi,\omega),\qquad
 m^{X^+(\xi)}\le r(\xi,\omega)\le M^{X^+(\xi)}.
\]
The assertion is simultaneous over all resampled configurations;
goodness is a property of all relevant loops. Lemma~\ref{lem:tail}
now gives
\begin{equation}\label{eq:tilted-tail-conditional}
 \tP_w(X_y^\sigma\ge k\mid\xi)
   \le C Q^{X^+(\xi)}e^{-ck\log k}.
\end{equation}

Each exterior strand passes through a point of $\partial B_y(8\sigma)$
and extends at least $4\sigma$ from that point. It crosses
$A_{y''}(\sigma,2\sigma)$ for a nearest grid point
$y''\in\sigma\Z^2\cap A_y(7\sigma,9\sigma)$. There are at
most $n_0$ such points. If its pair is not good in $\calG$, the
descending property replaces its crossing count by a sum of at most
$n_1$ good counts at scale $\sigma/8$. At the lowest scale a
deterministic bound suffices. Thus $X^+$ is dominated by at most
$n_0n_1$ good neighbouring strand counts, with an absolute
bottom-scale bound.

Fix a top scale $s$ and set $j_0=2n_0n_1$. Let $\Psi$ be the
supremum of $\tE_wQ^{j_0X_y^\sigma}$ over the good pairs at
scales $s8^{-l}\ge\sigma_{\min}$. It is finite before any
bootstrap, because $X_y^\sigma\le C\sigma\le Cs$
deterministically. H\"older over the neighbouring counts in
\eqref{eq:tilted-tail-conditional} gives
\[
 \tP_w(X_y^\sigma\ge k)\le Ce^{-ck\log k}\Psi.
\]
Summing tails and including the bottom-scale alternative yields
\[
 \Psi\le\max\left(C',\,
 1+\sum_{k\ge1}Q^{j_0k}
              \min(1,Ce^{-ck\log k}\Psi)\right).
\]
For large $\Psi$, split the sum at
$k_1=\lceil\log\Psi/(4j_0\log Q)\rceil$. Below $k_1$ the
sum is at most $C''\Psi^{1/4}$; above it the superexponential
tail bounds the sum by a constant for all sufficiently large
$\Psi$. Hence $\Psi\le\max(C',C''\Psi^{1/4}+C''')$, forcing
a bound independent of $s$ and $w$. The resulting tail bound
gives \eqref{eq:tilted-moment} for every $j$.
\end{proof}

The conditioning in Lemma~\ref{lem:tail} concerns the exterior of
the annulus in which crossings are tested. Lemma~\ref{lem:tilted}
does not require a uniform estimate under arbitrary adjacent loop
data. Instead it controls the exterior strand counts under the same
tilted law by the descending-family bootstrap.

\section{A measurable matching space for loop collections}\label{app:matching}

We give the metric realization of the spherical collection topology
used in \cite[Section~1.2]{openai-2026-223a,openai-2026-223f}.
Multiplicity is retained even when two loops have the same image;
constant loops are omitted from collections.

Give the Riemann sphere the chordal metric
\[
 \chi(z,w)=\frac{2|z-w|}{\sqrt{(1+|z|^2)(1+|w|^2)}},\qquad
 \chi(z,\infty)=\frac2{\sqrt{1+|z|^2}}.
\]
For continuous loops define $d_{\calL}$ as the infimum of uniform
$\chi$-distance over circle homeomorphisms, allowing reversal.
Identify loops at zero distance. This is a separable metric space
$\calL$: piecewise spherical geodesic interpolations from a countable
dense set approximate every parametrized loop, and passage to the
quotient is 1-Lipschitz. The image of a loop is well-defined and
\begin{equation}\label{eq:diam-lipschitz}
 |\dia_\chi\ell-\dia_\chi\ell'|\le2d_{\calL}(\ell,\ell').
\end{equation}
Let $\calL_+=\{\dia_\chi>0\}$ and let $\calS$ consist of
multisets of loops in $\calL_+$ with finitely many members of
spherical diameter greater than $\eps$ for each $\eps>0$.
An $\eps$-matching is a partial bijection matching loops at
$d_{\calL}$-distance at most $\eps$ and leaving only loops of
spherical diameter at most $\eps$ unmatched, in either collection.
Let $d(\Gamma,\Gamma')$ be the infimum of such $\eps$.

\begin{lemma}[Metrization]\label{lem:metric}
The chain distance
\[
 D(\Gamma,\Gamma')=
 \inf\left\{\sum_{i=1}^m d(\Gamma^{i-1},\Gamma^i)^{1/3}:
        \Gamma^0=\Gamma,\ \Gamma^m=\Gamma'\right\}
\]
is a separable metric on $\calS$ and
\begin{equation}\label{eq:metric-bounds}
 \tfrac12d^{1/3}\le D\le d^{1/3}.
\end{equation}
Its convergent sequences are exactly the sequences admitting
matchings with errors tending to zero.
\end{lemma}
\begin{proof}
Composition of an $\eps_1$-matching and an $\eps_2$-matching
matches retained pairs at distance at most $\eps_1+\eps_2$.
A loop lost in the composition has diameter at most
$\eps_1+2\eps_2$ or $2\eps_1+\eps_2$, by
\eqref{eq:diam-lipschitz}. Consequently
\[
 d_{02}\le d_{01}+d_{12}+\max(d_{01},d_{12})
          \le3\max(d_{01},d_{12}),\qquad
 d_{03}\le7\max(d_{01},d_{12},d_{23}).
\]
Symmetry follows by inverting matchings. If $d(\Gamma,\Gamma')=0$,
fix a loop class of diameter $a>0$. Only finitely many classes
in either collection have diameter greater than $a/2$.
For matching error less than $a/4$ and the minimum positive
distance between those classes, every copy of the fixed class
must match an identical copy. Applying the argument in both
directions proves equality of its multiplicities. Thus $d=0$
implies equality of collections.

Put $\psi=d^{1/3}$. The three-step bound gives
$\psi(x_0,x_3)\le2\max_{i=1,2,3}\psi(x_{i-1},x_i)$.
For any finite chain, induction proves
$\psi(x_0,x_m)\le2\sum_i\psi(x_{i-1},x_i)$.
Indeed, split the total sum at its last partial sum not exceeding
half the total. The two outer subchains have length sums at most
half the total; induction bounds their endpoint distances by the
total, and the middle step is also at most the total. The
three-step bound closes the induction. This proves
\eqref{eq:metric-bounds}; concatenation proves the triangle
inequality for $D$, and positivity follows from that of $d$.

For separability, retain the finitely many loops of diameter
greater than $\eps/3$ and approximate each within $\eps/3$
by a loop in a fixed countable dense subset of $\calL_+$.
The resulting finite multiset is $d$-close within $\eps$.
All such finite multisets form a countable dense set. The final
assertion follows from \eqref{eq:metric-bounds}.
\end{proof}

The use of a chain metric is necessary: the matching distance
$d$ itself need not satisfy the triangle inequality. The metric
just constructed gives the Borel sigma field and ordinary weak
convergence used here. In particular the loop-limit theorems are
read as weak convergence of Borel laws on $(\calS,D)$ to the
standard nested whole-plane CLE law. Skorokhod representation
applies because the space is separable; completeness is not needed
for the separable-support version of that theorem.

\begin{lemma}[Borel loop functionals]\label{lem:borel}
Let $\calL_b$ be the loops avoiding infinity.
The following assertions hold.
\begin{enumerate}
\item The sets $\calL_+$ and $\calL_b$ are open. Hitting an open
set is an open condition. On $\calL_+$, the condition
$\dia\ell>a$ is open for $a\ge0$, with Euclidean diameter
interpreted as infinity for a nonconstant loop through infinity.
Euclidean diameter is continuous on $\calL_b$.
\item On $\calL_b\times\C$, the set
$\{(\ell,z):z\notin\ell,\ \ind(\ell,z)\ne0\}$ is open.
For every finite signed Borel measure $\nu$,
$\ell\mapsto\nu(\Int\ell)$ is Borel on $\calL_b$.
\item If $B\subset\calL$ is Borel and
$\inf_{\ell\in B}\dia_\chi\ell>0$, then
$N_B(\Gamma)=\#(\Gamma\cap B)$ is a finite Borel function.
It is lower semicontinuous for open $B$, and continuous at
collections with no member on $\partial B$. Finite sums and
products of Borel loop functions over $\Gamma\cap B$ are Borel.
\item If $\ell$ meets $\overline B_R$ and $\dia\ell\ge a>0$,
then
\begin{equation}\label{eq:spherical-lower}
 \dia_\chi\ell\ge\frac{a}{1+(R+a/2)^2}.
\end{equation}
\item The joint trace set
$\{(\Gamma,z)\in\calS\times\C:z\in\bigcup\Gamma\}$ is Borel.
\end{enumerate}
\end{lemma}
\begin{proof}
The first claims follow from uniform convergence and
\eqref{eq:diam-lipschitz}. For a bounded loop in $\overline B_A$,
sufficiently close spherical curves lie in $B_{A+1}$ and their
Euclidean curve distance is at most $C_A$ times their spherical
distance. For a nonconstant loop through infinity its finite image
is unbounded, so two finite points witness every strict lower
diameter bound. Restricting that assertion to nonconstant loops
excludes the constant loop at infinity.

For the second assertion, let $r=\dist(z,\ell)>0$.
Sufficiently close loop parametrizations and a sufficiently nearby
point can be joined by straight-line homotopies that stay at
positive distance from the point. The absolute index is therefore
locally constant off the trace. Section integration of the Borel
interior indicator gives the claim for positive measures; Jordan
decomposition gives the signed case.

For the count assertion fix a positive diameter lower bound
$\beta$ and put $U=\{\dia_\chi>\beta/2\}$. The count of an
open subset of $U$ is lower semicontinuous: any finite set of
witness loops is eventually matched injectively into that open
set. The class of Borel subsets of $U$ with measurable counts
is a Dynkin system, closed under relative complements because
$N_U$ is finite, and under disjoint countable unions by monotone
limits. It contains the open sets, a generating pi system.
Thus all Borel counts are measurable. If no limit loop lies on
$\partial B$, only finitely many possible matches have diameter
greater than $\beta/2$, and membership in $B$ eventually agrees
for each; this proves continuity. Simple-function approximation
proves measurability of finite sums. Products follow by counting
zero and negative factors and exponentiating the sum of
$\log|g|$ over nonzero factors.

For \eqref{eq:spherical-lower}, choose $p\in\ell\cap\overline B_R$.
Connectedness and the diameter condition give a point $p'$ with
$|p-p'|=a/2$. Both points lie in $\overline B_{R+a/2}$, so
their chordal distance gives the bound.

Finally let $E_{m,k}$ be the set of pairs $(\Gamma,z)$ for which
some loop has diameter $>1/m$ and distance less than $1/k$ from
$z$. The open loop conditions and \eqref{eq:spherical-lower}
show that $E_{m,k}$ is open in the product space. Local finiteness
implies that only finitely many loops of diameter $>1/m$ can meet
$\overline B_1(z)$, so
$\bigcap_kE_{m,k}$ is exactly the event that $z$ lies on a loop
of diameter $>1/m$. The trace set is $\bigcup_m\bigcap_kE_{m,k}$.
\end{proof}

\begin{lemma}[Lattice measurability and redrawing]\label{lem:redraw}
On the Borel event that all medial strands are finite, the lattice
loop collection is a Borel random element of $\calS$.
Suppose a redrawing is determined by each loop's cyclic list of
edges and pairings and moves its parametrized curve by at most
$r\delta$ in Euclidean distance. Then the redrawn collection is
also Borel and has the same weak limit as the original as
$\delta\downarrow0$.
\end{lemma}
\begin{proof}
The event that the strand through a specified medial edge closes
in a finite box is a cylinder event; intersecting over edges and
taking a union over boxes gives the finiteness event. A loop of
spherical diameter greater than $\eps$ must meet $B_{4/\eps}$,
since the complement has spherical diameter at most $\eps$.
Only finitely many medial edges meet that ball (enlarged by
$r\delta$ for a redrawing), so each lattice collection is in
$\calS$.
At a configuration of finite loops, all loops meeting this ball
are fixed by finitely many pairings. Agreement on those pairings
matches every loop except loops outside $B_{4/\eps}$, which
have diameter at most $\eps$. This proves continuity on the
finiteness event, and hence Borel measurability.
The identity matching between corresponding loops has error
at most $2r\delta$, because $\chi\le2|\cdot|$.
Thus $D\le(2r\delta)^{1/3}$ deterministically. Portmanteau
applied to closed $t$-neighbourhoods, followed by $t\downarrow0$,
transfers weak convergence in either direction.
\end{proof}

\section{The lattice electric identity and its normalization}\label{app:electric}

We derive the lattice limit used in Section~\ref{sec:continuum}.
The finite orientation algebra comes from Lis \cite[Section~2]{lis-2021}.
The passage from his torus limit to the balanced plane law uses
zero-slope uniqueness \cite[Theorem~1.2]{pei-uniqueness}. The
Gaussian normalization is then supplied by
\cite[Theorem~1.1(1)]{openai-2026-225}. We take both as given, from
preprints that have not been refereed, see Section~\ref{sec:status}. We use the
height theorem for the finite-energy circle measures specified
below.

\begin{proposition}[Lattice electric limit]\label{prop:lattice-electric}
For $1\le q<4$ and every fixed $\phi$ in \eqref{eq:charges},
\begin{equation}\label{eq:lattice-electric}
 \lim_{\delta\downarrow0}\FK_\delta[A_\phi]
   =\exp\left(-\frac{\sigma^2}{2}\Sigma(\phi)\right),\qquad
 \sigma^2=\frac2{\pi-\lambda}.
\end{equation}
The limit holds through arbitrary positive real meshes.
\end{proposition}

\subsection{Finite orientation algebra and the plane limit}
For the finite algebra and law identification, allow $1\le q\le4$ and put
$c_6=2\cos(\lambda/2)\in[\sqrt3,2]$. On the six-vertex
lattice $\Z^2$, assign weight $c_6$ to alternating vertices and
weight one to the others. The height is one unit higher on the face
to the left of an arrow. A face $f$ with lower-left corner $(k,l)$
is represented by the half-open square $Q_f=[k,k+1)\times[l,l+1)$.
Color it black when $k+l$ is even. The graph $G_\bullet$ on
black-face centres, with adjacent centres across a shared vertex,
is a rotated square lattice of side $\sqrt2$.
For FK on $G_\bullet$ with $q=(c_6^2-2)^2$, the interfaces run
along the six-vertex edges; the local pairing avoids the open
primal diagonal, or the open dual diagonal when the primal edge
is closed.

Let $m(f)$ be finitely supported real face charges of total sum zero,
supported in a box of faces $B$. Write $E^\circ(B)$ for edges
between faces of $B$. On a large torus, local height differences
inside $B$ are well-defined by the ice rule, regardless of the
global periods. Hence
$X=\sum_{f\in B}m(f)h_B(f)$ is a local function of its arrows.
An oriented loop contributes a local height $h_{B,\vec\ell}$,
and additivity of the edge crossing sums gives
\[
 X=\sum_{\vec\ell}\Theta(\vec\ell),\qquad
 \Theta(\vec\ell)=\sum_fm(f)h_{B,\vec\ell}(f).
\]
Reversal changes the sign of $\Theta$, and $\Theta=0$ unless
the loop uses an edge of $E^\circ(B)$.

Lis's algebra \cite[(2.1)--(2.3)]{lis-2021} assigns an oriented
loop the factor $e^{i\lambda w(\vec\ell)}$, where $w=\pm1$
for the two orientations of a contractible loop and $w=0$ for
a noncontractible torus loop. Summation over orientations
projects to the six-vertex law $\mu_N$ and induces the positive
unoriented loop law $\varphi_N$. Applying the same orientation
sum with $e^{iX}$ inserted gives the exact finite identity
\begin{equation}\label{eq:finite-bkw}
 \E_{\mu_N}e^{iX}
 =\E_{\varphi_N}\prod_{\ell}
     \frac{\cos(\lambda w(\vec\ell)+\Theta(\vec\ell))}
          {\cos(\lambda w(\vec\ell))}.
\end{equation}
The quotient is unchanged by reversing a loop. At most
$|E^\circ(B)|$ factors are nonunit, and its absolute value is
bounded by $(\cos\lambda)^{-|E^\circ(B)|}$, uniformly in $N$.
For a finite plane loop oriented with $w=1$, its winding height
equals one on the enclosed faces and zero outside, up to a constant.
Its quotient is therefore $c(m(\Int\ell))$.

To pass \eqref{eq:finite-bkw} to the plane without a locality
assumption on the whole product, let $T_R$ be the event that every
loop through $E^\circ(B)$ closes inside a box of radius $R$.
This is a local event. On $T_R$, both the torus product and the
plane product equal the same bounded local function, once the
torus is large enough. Lis's loop-limit theorem
\cite[Lemma~3.1]{lis-2021} gives $\varphi_N\Rightarrow\varphi_q$,
the critical FK law on $G_\bullet$. There are no infinite primal
or dual clusters for $1\le q\le4$ \cite{dst-2017}, so all
interfaces are finite and $\varphi_q(T_R^c)\to0$.
The uniform product bound shows that the error from $T_R^c$
is at most a constant times
$\varphi_N(T_R^c)+\varphi_q(T_R^c)$. Take $N\to\infty$ and
then $R\to\infty$. Lis's arrow-limit theorem
\cite[Theorem~1.1(i)]{lis-2021} gives an arrow law $\mu^{c_6}$,
and we obtain
\begin{equation}\label{eq:plane-bkw}
 \E_{\mu^{c_6}}\exp\left(i\sum_fm(f)h(f)\right)
   =\varphi_q\prod_{\ell}c\bigl(m(\Int\ell)\bigr).
\end{equation}

\subsection{Identification of the height law}
Let $\Pp_{c_6}$ be the balanced plane law: first take the long
direction of a torus to infinity with equal numbers of left and
right arrows in every vertical column of horizontal edges, then
take its even transverse size to infinity. This is the law in
\cite[Theorem~1.1]{openai-2026-225}, and the law denoted
$\Pp_{\Z^2}$ in \cite[Theorem~2.2]{dkl-2026}.
The zero-slope uniqueness theorem \cite[Theorem~1.2]{pei-uniqueness}
states that for $a=b=1$ and $1<c_6\le2$, every gradient Gibbs
law invariant and ergodic under $\Z^2$ translations, with slope
zero, equals $\Pp_{c_6}$.

We check these properties for Lis's law. Translation invariance
and ergodicity under each nontrivial translation follow from
\cite[Theorem~1.1(i),(iii)]{lis-2021}. Finite torus laws are
invariant under global arrow reversal, so their limit is too.
Reversal negates height increments, which are bounded, so their
expectations vanish and the slope is zero.

For completeness the Gibbs property also survives this limit.
For a box $\Lambda$ of faces, resample the arrows on edges having
an adjacent face in $\Lambda$, keeping all other arrows fixed.
The admissible resamplings have weights equal to the product of
vertex weights incident to these edges. The normalized kernel
$\gamma_\Lambda$ depends on only finitely many exterior arrows.
On a sufficiently large torus the identical kernel satisfies
$\mu_N\gamma_\Lambda=\mu_N$, since weights at all other vertices
cancel in the conditional probability. For a local observable
$f$, both $f$ and $\gamma_\Lambda f$ are local; taking weak
limits gives $\mu^{c_6}\gamma_\Lambda=\mu^{c_6}$.
For an arbitrary finite set of faces, enclose it in a box and
use consistency of the resampling kernels. Thus the gradient law
of $\mu^{c_6}$ is Gibbs. Uniqueness gives
\begin{equation}\label{eq:law-identify}
 \mu^{c_6}=\Pp_{c_6}
\end{equation}
as arrow laws, since height gradients and arrows determine one
another. In particular the polynomial mixing estimate
\cite[Theorem~1.1(ii), (1.1)]{lis-2021} holds for $\Pp_{c_6}$.

\subsection{Coordinate map and fixed finite-energy measures}
For a compactly supported neutral measure $\nu$, set
$m_{\nu,\delta}(f)=\nu(\delta Q_f)$. These are finitely many
neutral face charges, and
\[
 \sum_fh(f)m_{\nu,\delta}(f)
    =\langle h^{(\delta)},\nu\rangle,\qquad
 h^{(\delta)}(x)=h(x/\delta),
\]
where the face height uses the half-open convention. If $\nu$
is a finite combination of circle measures, it gives zero mass
to the grid. Its mass on the union of enclosed faces is thus its
mass on the index interior of the straight loop drawing.
Equivalently, separating bounces inside discs of radius $r$ and
letting $r\downarrow0$ gives the same value: the difference is
supported on the grid and these shrinking discs, a set of
$|\nu|$-mass tending to zero. Formula \eqref{eq:plane-bkw}
therefore gives the finite lattice electric identity for circles.

The exact map from the medial lattice of $\delta\Z^2$ to this
six-vertex lattice is
\begin{equation}\label{eq:coordinate-map}
 S=\sqrt2R_{\pi/4},\qquad v=(1/2,1/2),\qquad g_\delta(x)=Sx-\delta v.
\end{equation}
Indeed $S$ sends medial vertices to
$\delta(\Z^2+(1/2,1/2))$ and the primal lattice to
$\delta\{(k,l):k+l\text{ even}\}$. Subtracting $\delta v$
sends the former to $\delta\Z^2$ and the latter to the black-face
centres. It preserves the FK graph and its local interface pairings.
Consequently, for the normalization used in the main text,
\begin{equation}\label{eq:shifted-pairing}
 \FK_\delta[A_\phi]
 =\E_{\Pp_{c_6}}
       e^{i\langle h^{(\delta)},(g_\delta)_*\phi\rangle}.
\end{equation}

We now return to $q<4$, so $c_6<2$.
The height theorem \cite[Theorem~1.1(1)]{openai-2026-225} gives,
for every fixed compactly supported neutral signed measure $\nu$
with
\[
 \iint\log_+\frac1{|x-y|}\,|\nu|(\dd x)|\nu|(\dd y)<\infty,
\]
the convergence
\begin{equation}\label{eq:height-input}
 \langle h^{(\delta)},\nu\rangle
 \ \Longrightarrow\ \mathcal N(0,\sigma(c_6)^2\Sigma(\nu)),\qquad
 \sigma(c_6)^2=\frac2{\arccos(1-c_6^2/2)}.
\end{equation}
This uses the same height sign, half-open faces and kernel
$-(2\pi)^{-1}\log|x-y|$ as above, and holds as $\delta\downarrow0$
through arbitrary positive real values. Finite circle combinations
meet the absolute-energy condition: their self-interaction is the
integrable logarithm of a sine, and the cross-interactions are
finite, including intersecting or coincident circles.
Since $1-c_6^2/2=-\sqrt q/2$, the variance in
\eqref{eq:height-input} is $\sigma^2=2/(\pi-\lambda)$.
Bounded continuity of $e^{ix}$ then gives the Gaussian
characteristic-functional limit for each fixed $\nu$.

\subsection{The mesh-dependent half-step translation}
The measure in \eqref{eq:shifted-pairing} depends on $\delta$;
we now control that dependence explicitly. Put $\psi=S_*\phi$,
which is a fixed neutral circle combination. Then
\begin{equation}\label{eq:half-step}
 \langle h^{(\delta)},(g_\delta)_*\phi\rangle
 =\langle h^{(\delta)},\psi\rangle+X_\delta,\qquad
 X_\delta=\int D(y/\delta)\,\psi(\dd y),
\end{equation}
where $D(z)=h(z-v)-h(z)$.
The two faces are identical, adjacent, or share a vertex, so
$|D(z)|\le2$. It is determined by the twelve edges of a
$2\times2$ block of faces, independently of the additive height
constant. Arrow reversal gives $\E D(z)=0$.
Lis's mixing estimate, transferred by \eqref{eq:law-identify},
and expansion of the five possible values of $D$ as event
indicators imply, for some $\kappa_L>0$,
\[
 |\operatorname{Cov}(D(z),D(z'))|
 \le\min\{4,C(|z-z'|-C_1)_+^{-\kappa_L}\},
\]
where $0^{-\kappa_L}=\infty$.
All functions here are bounded Borel functions of the arrows and
the evaluation point. Fubini therefore gives
\begin{align*}
 \E|X_\delta|^2
 &\le\iint\min\{4,C(|y-y'|/\delta-C_1)_+^{-\kappa_L}\}
                      |\psi|(\dd y)|\psi|(\dd y')
 \longrightarrow0.
\end{align*}
For $y\ne y'$ the integrand tends to zero; the diagonal has
zero $|\psi|\otimes|\psi|$ mass because circle measures are
nonatomic. The bound four permits dominated convergence.

Using $|e^{ia}-e^{ib}|\le|a-b|$ in \eqref{eq:half-step}, the
expectations in \eqref{eq:shifted-pairing} and the fixed-$\psi$
version differ by at most $(\E|X_\delta|^2)^{1/2}\to0$.
Finally,
\[
 \Sigma(S_*\phi)=\Sigma(\phi)
   -\frac{\log\sqrt2}{2\pi}\phi(\C)^2=\Sigma(\phi).
\]
Combining this identity with \eqref{eq:height-input} proves
Proposition~\ref{prop:lattice-electric}, including the unrestricted
mesh limit.

\end{document}